\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm,top=22mm,bottom=22mm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{mainresult}{Theorem}

\newtheorem{maincor}[mainresult]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[proposition]{Question}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\Homeo}{\mathrm{Homeo}}
\newcommand{\Symp}{\mathrm{Symp}}
\newcommand{\Ham}{\mathrm{Ham}}
\newcommand{\Flux}{\mathrm{Flux}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Fix}{\mathrm{Fix}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\title{The average transverse Euler class of minimal\\
uniquely ergodic foliations and flat homology sphere bundles}
\author{Nuutti Kuosa\\[-0.2em]
  {\small \href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}}}
\date{}
\hypersetup{
  pdftitle={The average transverse Euler class of minimal uniquely ergodic foliations and flat homology sphere bundles},
  pdfauthor={Nuutti Kuosa}
}

\begin{document}
\maketitle
\vspace{-0.8em}

\begin{abstract}
We give a negative answer to Problem~F.5.1 in Langevin's list and Problem~16.1
of Hurder. For every even codimension \(q\ge 2\) and every leaf dimension
\(p\ge q\), we construct a minimal, uniquely ergodic \(C^\infty\) foliation
on a closed oriented manifold with a smooth atomless transverse probability
measure \(\mu\) and \(e(Q)\cap[C_\mu]\ne 0\), where \(Q\) is the normal bundle
and \([C_\mu]\) is the Ruelle--Sullivan cycle.

For \(p=q=2\) the examples are suspensions on \(\Sigma_g\times\Sigma_h\)
with \(h\ge 2\). The average Euler number is \(2-2h\) times the sum of the
intersection pairings of the holonomy fluxes. This evaluates the transverse
symplectic class of Kotschick and Morita on a fixed base. We realize every
nonzero real value and impose minimality and unique ergodicity by adding
Hamiltonian generators. For fixed \(h\), the least base genus grows linearly
in the absolute value of the prescribed number.

We also prove vanishing of the average transverse Euler class for \(C^2\)
flat bundles with oriented even-dimensional rational homology sphere fibers
and an atomless invariant probability measure. The proof uses a diagonal
intersection estimate and three pairwise projections of the triple fiber
product. For surface fibers we compare the diagonal and product cycles
directly. They agree for smoothly trivial torus bundles with holonomy in the identity
component of the symplectomorphism group and can differ
in every higher genus even when the average Euler number vanishes.
\end{abstract}

\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 57R30, 57R20. Secondary 53D22, 37C85.

\smallskip
\noindent\textbf{Keywords.}
Average transverse Euler class, Ruelle--Sullivan cycle, minimal foliation,
unique ergodicity, flux homomorphism, flat bundles, rational homology spheres.

\section{Introduction}\label{sec:intro}

Let \(V\) be a closed connected oriented smooth manifold of dimension \(p+q\),
equipped with an oriented foliation \(\mathcal{F}\) of leaf dimension \(p\) and
even codimension \(q=2m\ge 2\), whose normal bundle \(Q=TV/T\mathcal{F}\) is
oriented. Let \(e(Q)\in H^q(V;\R)\) (also denoted \(\chi(Q)\) in
\cite{Lan92,Hur03}) be the real Euler class of \(Q\). Given a
holonomy-invariant transverse Radon measure \(\mu\) for \(\mathcal{F}\), Ruelle
and Sullivan \cite{RS75,Sul76} associate a closed \(p\)-current \(C_\mu\)
representing a homology class \([C_\mu]\in H_p(V;\R)\), called the
\emph{foliation cycle} of \(\mu\). In analogy with the average Euler class of
leaves, Mitsumatsu introduced the \emph{average transverse Euler class}
(see \cite{HM94} and \cite[Section~16]{Hur03}):
\[
  e(Q)\cap [C_\mu] \;\in\; H_{p-q}(V;\R).
\]
A transverse measure is \emph{atomless} if every singleton in every
transversal has measure zero. The holonomy orbit of a point of
positive mass meets a finite complete system of relatively compact
transversals in only finitely many points, since all have the same mass. Taking these
transversals in a finite cover by smaller foliation boxes shows that the
corresponding leaf is compact. In particular, every invariant transverse
Radon measure is atomless when there are no compact leaves.

Hurder and Mitsumatsu \cite{HM91} and Mitsumatsu \cite{Mit92} proved that
\([C_\mu]\cdot[C_\mu]=0\) for atomless transverse measures. In \cite{HM94},
Hurder and Mitsumatsu established the vanishing of \(e(Q)\cap[C_\mu]\) for
\emph{almost compact} non-atomic
transverse measures (as well as vanishing for certain transverse measures
supported in the interior). Their unpublished manuscript \cite{HMam}
also treats amenability. Corollary~1.2 concerns the Lebesgue measure class
and absolutely continuous transverse measures, Theorem~1.4 assumes
complete amenability with respect to the transverse measure class, and
Theorem~1.6 concerns limits of amenable sequences.

Hurder asked the following question in Langevin's list from the 1992 Rio
meeting \cite{Lan92} and again in his 2003 problem set \cite{Hur03}.
\begin{question}[Problem~F.5.1 \cite{Lan92}, Problem~16.1 \cite{Hur03}]\label{q:f51}
Let \(\mathcal{F}\) be a \(C^2\) (or \(C^1\)) foliation of even codimension
\(q=2m\) on a compact oriented manifold \(V^{p+q}\) without boundary, with
oriented tangent bundle \(T\mathcal{F}\) and oriented normal bundle \(Q\), and
let \(\mu\) be a holonomy-invariant transverse measure without atoms. Does
\(e(Q)\cap[C_\mu]=0\) hold in \(H_{p-q}(V;\R)\), in particular when
\(\mathcal{F}\) has no compact leaves?
\end{question}

We give counterexamples for every even \(q\ge 2\) and every \(p\ge q\).
In the surface case we prescribe the average Euler number and control the
required base genus. A second result identifies a class of fibers for which
vanishing holds for every atomless invariant probability measure.

\subsection*{Main results}

\begin{mainresult}[Minimal uniquely ergodic counterexamples]\label{thm:A}
Let \(h\ge 2\), \(m\ge 1\), \(q=2m\), \(p\ge q\), and
\(\lambda\in\R\setminus\{0\}\). There exists a closed connected oriented smooth
\((p+q)\)-manifold \(V\) equipped with a \(C^\infty\) foliation \(\mathcal{F}\)
of leaf dimension \(p\) and codimension \(q\), with oriented tangent bundle
\(T\mathcal{F}\) and oriented normal bundle \(Q=TV/T\mathcal{F}\), such that:
\begin{enumerate}
\item \(\mathcal{F}\) is \emph{minimal}: every leaf of \(\mathcal{F}\) is dense
in \(V\) (in particular, \(\mathcal{F}\) has no compact leaves);
\item Up to positive scalar multiples there is a unique nonzero
holonomy-invariant transverse Radon measure \(\mu\). It is smooth, strictly
positive and atomless. We normalize it to mass \(1\) on the complete fiber
transversal \((\Sigma_h)^m\) in the construction below.
\item when \(p=q=2\), \(V=E_\rho\cong \Sigma_g\times\Sigma_h\) is a smoothly
trivial surface bundle over a closed oriented surface \(\Sigma_g\) (hence has
signature \(\sigma(V)=0\)), its Ruelle--Sullivan cycle has vanishing
self-intersection \([C_\mu]\cdot[C_\mu]=0\) (since
\(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\)), and its
average transverse Euler number is
\[
  \bigl\langle e(Q),[C_\mu]\bigr\rangle \;=\; \lambda(2-2h) \;\neq\; 0;
\]
\item in general (\(p=2m+k\) with \(k\ge 0\)), \(V=(E_\rho)^m\times N^k\) for
any closed connected oriented smooth \(k\)-manifold \(N^k\), and
\[
  e(Q)\cap[C_\mu] \;=\; \bigl(\lambda(2-2h)\bigr)^m\cdot\bigl([\pt]\times[N^k]\bigr)
  \;\neq\; 0 \;\in\; H_{p-q}(V;\R).
\]
\end{enumerate}
\end{mainresult}

Theorem~\ref{thm:A} answers both formulations of Question~\ref{q:f51},
including the case without compact leaves. The examples have smooth
transverse symplectic forms. In the case \(p=q=2\), the parameter
\(\lambda\) prescribes the average Euler number up to the factor \(2-2h\).

The core of Theorem~\ref{thm:A} is an exact cohomological evaluation for flat
area-preserving surface bundles whose holonomy lies in the identity component
\(\Symp_0(\Sigma_h,\omega)\) of the symplectomorphism group of a closed oriented
surface \((\Sigma_h,\omega)\) of area \(\int_{\Sigma_h}\omega=1\). Let
\(\{a_k,b_k\}_{k=1}^g\) be a standard symplectic generating set of
\(\pi_1(\Sigma_g)\) satisfying \(\prod_{k=1}^g [a_k,b_k]=1\) (with commutator
convention \([a,b]=aba^{-1}b^{-1}\)). For \(h\ge 2\), the group
\(\Symp_0(\Sigma_h,\omega)\) is contractible by the theorems of Earle--Eells
\cite{EE69}, Gramain \cite{Gra73}, and Moser \cite{Mos65}, so the flux
homomorphism \(\Flux\colon\Symp_0(\Sigma_h,\omega)\to H^1(\Sigma_h;\R)\) is a
well-defined surjective group homomorphism with kernel \(\Ham(\Sigma_h,\omega)\).

\begin{mainresult}[The flux pairing, after Kotschick--Morita]\label{thm:B}
Let \(h\ge 2\), let \((\Sigma_h,\omega)\) be a closed oriented surface with
\(\int_{\Sigma_h}\omega=1\), and let
\(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\) be any homomorphism
(\(g\ge 1\)). Let \(\pi\colon E_\rho\to\Sigma_g\) be the associated flat
\(\Sigma_h\)-bundle with horizontal foliation \(\mathcal{F}\), vertical tangent
bundle \(Q=T_v E_\rho\), and smooth transverse probability measure \(\mu\)
induced by \(\omega\). Then:
\begin{enumerate}
\item \(E_\rho\) is smoothly fiberwise symplectomorphic to the product
\(\Sigma_g\times\Sigma_h\), the transverse area form \(\omega_{\mathrm{trans}}\)
satisfies \(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\)
and represents \(\PD_{E_\rho}([C_\mu])\), and
\begin{equation}\label{eq:flux-cup}
  \bigl\langle e(T_v E_\rho),[C_\mu]\bigr\rangle
  \;=\; \int_{E_\rho} e(T_v E_\rho)\wedge\omega_{\mathrm{trans}}
  \;=\; (2-2h)\sum_{k=1}^g\int_{\Sigma_h}
        \Flux\bigl(\rho(a_k)\bigr)\wedge\Flux\bigl(\rho(b_k)\bigr).
\end{equation}
\item In universal group cohomology, \eqref{eq:flux-cup} identifies the
Ruelle--Sullivan pairing with the degree-\(2\) fiber integral
\(\pi_!(e\cdot w)=(2-2h)\,\Flux^*(\Omega_{H^1})\in H^2(\Symp_0(\Sigma_h,\omega)^\delta;\R)\),
where \(w=[\omega_{\mathrm{trans}}]\) is the unit-area transverse symplectic
class (satisfying \(\pi_!(w)=1\) and \(\pi_!(w^2)=0\), and matching the
rescaled Kotschick--Morita class \(v=(2h-2)w\) of \cite{KM05,KM07} by
definition), and \(\Omega_{H^1}\in H^2(H^1(\Sigma_h;\R)^\delta;\R)\) is the
cohomology class represented by the bilinear inhomogeneous \(2\)-cocycle
\((\theta,\psi)\mapsto\tfrac{1}{2}\int_{\Sigma_h}\theta\wedge\psi\) (which
pairs with the \(2\)-cycle \([\theta\mid\psi]-[\psi\mid\theta]\) to
\(\int_{\Sigma_h}\theta\wedge\psi\), so its antisymmetrization is the
symplectic intersection form
\(\mathrm{Alt}(\Omega_{H^1})(\theta,\psi)=\int_{\Sigma_h}\theta\wedge\psi\)).
\item When \(g=1\) (\(B=T^2\), with holonomy generated by a commuting
pair \(\phi,\psi\in\Symp_0(\Sigma_h,\omega)\)), the vanishing
\(\langle e(T_v E_\rho),[C_\mu]\rangle=0\) is equivalent to
\(\int_{\Sigma_h}\Flux(\phi)\wedge\Flux(\psi)=0\); hence vanishing for all
commuting pairs in \(\Symp_0(\Sigma_h,\omega)\) is equivalent to the theorem of
Kawasaki--Kimura--Matsushita--Mimura \cite[Theorem~1.1]{KKMM23}.
\end{enumerate}
\end{mainresult}

Theorem~\ref{thm:B}(2) is the unit-area formulation of the computation
of Kotschick and Morita \cite[\S3, Lemma~7 and Propositions~8--9]{KM07}.
Their nontriviality result already gives a nonzero average Euler number
by the identification of the Ruelle--Sullivan cycle with the Poincar\'e
dual of the transverse area class. The construction below prescribes
the value and ensures that every leaf is dense and that the transverse
measure is unique.

The first handle carries a pair of symplectomorphisms with prescribed
flux pairing. Its commutator is Hamiltonian and can be cancelled by
finitely many Hamiltonian commutators by Banyaga's theorem
\cite{Ban78,Ban97}. Additional handles of the form \((f,\id)\) carry
the Hamiltonian generators from Lemma~\ref{lem:minimal-ue}. They
preserve the surface relation and the prescribed pairing. For fixed
\(h\), Proposition~\ref{prop:mw} and Corollary~\ref{cor:gmin} give a
linear bound on the pairing in terms of \(g-1\) and the corresponding
linear growth of the least genus as \(|\lambda|\to\infty\).

The smooth measures of Theorem~\ref{thm:A} are equivalent to transverse
Lebesgue measure. In the terminology of \cite[Corollary~1.2]{HMam}, the
nonzero average therefore obstructs amenability of the measured leaf
relation in the Lebesgue class.

\subsection*{Geometric mechanism and obstructions}

In the trivialization \(\bar{\Phi}\) of Lemma~\ref{lem:triv}, write
\([B]=[\Sigma_g\times\{\pt\}]\), \([F]=[\{\pt\}\times\Sigma_h]\), and
\(\Omega=[\bar{\Phi}^*\omega_{\mathrm{trans}}]\). Its Poincar\'e dual
decomposes as
as
\[
  [C_\mu] \;=\; [B] \;+\; M \;+\; c\,[F] \;\in\; H_2(\Sigma_g\times\Sigma_h;\R),
\]
where \(M\in H_1(\Sigma_g;\R)\otimes H_1(\Sigma_h;\R)\) records the mixed
torus cycles generated by the holonomy fluxes along \(a_k,b_k\). Because
\(\omega_{\mathrm{trans}}^2\equiv 0\) (reflecting the vanishing of the
homological self-intersection of a non-atomic foliation cycle \cite{HM91}), we
have
\[
  0 \;=\; [C_\mu]\cdot[C_\mu] \;=\; 2c \;+\; M\cdot M
  \qquad\Longrightarrow\qquad
  c \;=\; -\tfrac{1}{2}(M\cdot M).
\]
When the fluxes along the base handles pair nontrivially on \(\Sigma_h\), the
mixed term satisfies \(M\cdot M=-2\sum_{k=1}^g\int_{\Sigma_h}\theta_k\wedge\psi_k\neq 0\),
which forces the diffuse foliation cycle \([C_\mu]\) to acquire a nonzero
vertical fiber component \(c\,[F]\) even though every leaf is everywhere
transverse to the fibers. Since \(e(T_v E_\rho)\) vanishes on \([B]\) and
\(M\) and evaluates to \(\chi(\Sigma_h)=2-2h\) on \([F]\), we obtain
\(\langle e(T_v E_\rho),[C_\mu]\rangle = c\,\chi(\Sigma_h) = -\tfrac{1}{2}(M\cdot M)(2-2h)\).

Three special cases illustrate the role of the fiber and the holonomy.
\begin{itemize}
\item \emph{Linear \(T^2\times T^2\) analogy.} On \(T^2\times T^2\) with
coordinates \((t_1,t_2,x,y)\), the constant-slope foliation spanned by
\(\partial_{t_1}+a\partial_x\) and \(\partial_{t_2}+b\partial_y\) has
transverse area form \(\omega_{\mathrm{trans}}=(dx-a\,dt_1)\wedge(dy-b\,dt_2)\),
giving \([C_\mu]=[T^2_B]+M+ab\,[T^2_F]\). Thus \(c=ab\neq 0\) already occurs
for linear planes in \(T^4\); it fails to refute Question~\ref{q:f51} solely
because \(\chi(T^2)=0\). Theorem~\ref{thm:A} transplants this tilting mechanism
to \(\Sigma_h\) (\(h\ge 2\)), where \(\chi(\Sigma_h)=2-2h\neq 0\).
\item \emph{Riemannian and locally symmetric foliations.} If \(\mathcal{F}\)
admits a holonomy-invariant transverse Riemannian metric (for instance an
isometric suspension or an irreducible locally symmetric quotient
\(\Lambda\backslash(\mathbb{H}^2\times\mathbb{H}^2)\)), then the transverse
Levi-Civita connection is a basic metric connection on \(Q\), so its
Chern--Weil Euler form \(e(Q)\) is a basic \(q\)-form; hence for every
closed \((p-q)\)-form \(\alpha\), \(\alpha\wedge e(Q)\) vanishes identically
on every plaque of \(\mathcal{F}\) (when \(q\ge 1\)), giving
\(e(Q)\cap[C_\mu]=0\) for \emph{every} holonomy-invariant transverse measure
\(\mu\) (without requiring a smooth transverse volume form).
\item \emph{Fixed-point obstruction.} Suppose the holonomy fixes
\(x_0\in\Sigma_h\) and each generator admits an isotopy from the identity
through symplectomorphisms fixing \(x_0\). This holds, for example, for
isotopies compactly supported off a common disk containing \(x_0\).
Use these paths in Lemma~\ref{lem:triv}. The horizontal section through
\(x_0\) is then the graph of a map \(s\colon\Sigma_g\to\Sigma_h\) constant
on the generating loops. Hence \(s^*\) vanishes on \(H^1\), and also on
\(H^2\) since the orientation class is a product of degree-one classes.
The graph represents \([B]\) by the K\"unneth decomposition. Its
horizontal tangent spaces annihilate \(\omega_{\mathrm{trans}}\), so
\(c=[B]\cdot[C_\mu]=0\).
\end{itemize}

For the vanishing result, we apply the diagonal intersection argument
of Hurder and Mitsumatsu \cite{HM91} to fiber products. A third copy of
the fiber allows us to isolate the Euler class using the three pairwise
diagonals.

\begin{mainresult}[Diagonal intersection lemma and rational homology sphere bundles]\label{thm:C}
Let \(B\) be a closed connected oriented smooth \(p\)-manifold, \(F\) a closed
connected oriented smooth manifold of even dimension \(2\le q=2m\le p\),
\(\Gamma=\pi_1(B)\), and \(\rho\colon\Gamma\to\Diff_+^2(F)\) a homomorphism.
Let \(E_\rho=\widetilde{B}\times_\Gamma F\xrightarrow{\pi} B\) be the
associated \(C^2\) flat \(F\)-bundle with normal bundle \(Q=T_v E_\rho\), let
\(W=E_\rho\times_B E_\rho=\widetilde{B}\times_\Gamma(F\times F)\) be its fiber
square, and let \(\delta\colon E_\rho\hookrightarrow W\) be the diagonal
embedding with image \(\Delta=\delta(E_\rho)\).
\begin{enumerate}
\item For every \(\Gamma\)-invariant Borel probability measure \(\mu\) on \(F\),
\[
  \delta_*\bigl(e(Q)\cap[C_\mu]\bigr) \;=\; \PD_W([\Delta])\cap[C_{\delta_*\mu}]
  \;\in\; H_{p-q}(W;\R),
\]
with \(\delta_*\) injective. On the other hand, for every \(\Gamma\)-invariant
Borel probability measure \(\nu\) on \(F\times F\) satisfying
\(\nu(\Delta_F)=0\),
\begin{equation}\label{eq:diag-vanish}
  \PD_W([\Delta])\cap[C_\nu] \;=\; 0 \;\in\; H_{p-q}(W;\R).
\end{equation}
In particular, for the examples of Theorem~\ref{thm:A} with \(p=q=2\), no
\(\Gamma\)-invariant probability measure \(\nu\) on \(\Sigma_h\times\Sigma_h\)
with \(\nu(\Delta_{\Sigma_h})=0\) can satisfy
\([C_\nu]=[C_{\delta_*\mu}]\in H_2(W;\R)\).
\item Suppose \(F\) is a closed oriented rational homology \(2m\)-sphere, i.e.,
\(H^*(F;\R)\cong H^*(S^{2m};\R)\) (in particular \(F=S^{2m}\)), and
\(p\ge 2m\). Then for every atomless \(\Gamma\)-invariant Borel probability
measure \(\mu\) on \(F\),
\begin{equation}\label{eq:sphere-vanish}
  e(T_v E_\rho)\cap[C_\mu] \;=\; 0 \;\in\; H_{p-2m}(E_\rho;\R).
\end{equation}
\end{enumerate}
\end{mainresult}

\begin{maincor}[Pontryagin vanishing and product-measure homology dichotomy]\label{cor:D}
\leavevmode
\begin{enumerate}
\item Let \(E_\rho\to B^{4m}\) be a \(C^2\) flat oriented \(S^{2m}\)-bundle
over a closed oriented \(4m\)-manifold whose underlying topological fiber
bundle is isomorphic (via a fiber-preserving, orientation-preserving
homeomorphism) to the unit sphere bundle \(S(\xi)\) of an oriented
rank-\((2m+1)\) real vector bundle \(\xi\to B^{4m}\) (which holds automatically
for every oriented \(S^2\)-bundle by Kneser's theorem \cite{Kne26}, and in the
\(C^\infty\) category by Smale's theorem \cite{Sma59}). If \(E_\rho\) admits an
atomless holonomy-invariant probability measure \(\mu\) on \(S^{2m}\), then
\[
  \bigl\langle p_m(\xi),[B^{4m}]\bigr\rangle \;=\; 0.
\]
In particular, every \(C^2\) flat oriented \(S^2\)-bundle over a closed oriented
\(4\)-manifold admitting an atomless invariant probability measure has
\(\langle p_1(\xi),[B^4]\rangle=0\).
\item Let \(E_\rho\to\Sigma_g\) be a flat oriented \(\Sigma_h\)-bundle
(\(h\ge 1\)) with holonomy in \(\Symp_0(\Sigma_h,\omega)\) that is smoothly
trivial as a fiber bundle, equipped with the transverse area measure
\(\mu=\omega\) and fiber square \(W=E_\rho\times_{\Sigma_g} E_\rho\).
When \(h=1\) (\(F=T^2\)), \([C_{\mu\times\mu}]=[C_{\delta_*\mu}]\) holds
identically in \(H_2(W;\R)\) (and \(e(T_v E_\rho)=0\)). By contrast, for every
\(h\ge 2\) there exist commuting \(C^\infty\) area-preserving flows supported
in disjoint annuli on \(\Sigma_h\) whose suspension over \(B=T^2\) satisfies
\(e(T_v E_\rho)\cap[C_\mu]=0\) yet
\([C_{\mu\times\mu}]\neq [C_{\delta_*\mu}]\) in \(H_2(W;\R)\).
\end{enumerate}
\end{maincor}

For smooth sphere bundles Maruyama \cite[Theorem~6.8]{Mar26} proves
vanishing of all universal Pontryagin classes for holonomy preserving a
content, which includes the content induced by any invariant probability
measure. Corollary~\ref{cor:D}(1) gives a direct \(C^2\) argument for
the indicated Pontryagin number under its atomlessness and linearization
hypotheses. Theorem~\ref{thm:C}(2) concerns the full cap product and
also applies to rational homology spheres.

\subsection*{Organization of the paper}

Section~\ref{sec:prelim} fixes conventions and recalls the foliation
cycle. Section~\ref{sec:flux-cup} proves the flux formula.
Section~\ref{sec:counterexample} constructs the examples and proves the
genus bounds. Section~\ref{sec:diagonal} treats diagonal intersections,
homology sphere bundles and the comparison of the two cycles for surface
fibers.

\section{Conventions, Ruelle--Sullivan cycles, and flat bundles}\label{sec:prelim}

\subsection{Orientations, cross products, Poincar\'e duality, and cap products}

For oriented manifolds \(M^r\) and \(N^s\), the product \(M^r\times N^s\)
carries the product orientation given by concatenating a positively oriented
frame of \(TM\) with a positively oriented frame of \(TN\). For differential
forms \(a\in\Omega^r(M)\) and \(b\in\Omega^s(N)\) (and their de~Rham cohomology
classes), we denote the cross product by
\[
  a\times b \;:=\; \pr_1^* a\wedge\pr_2^* b \;\in\; \Omega^{r+s}(M\times N).
\]
For a closed connected oriented \(n\)-manifold \(W\) and a closed oriented
submanifold \(Z^{n-q}\subset W\) of codimension \(q\), we orient the normal
bundle \(N_{Z/W}\) so that \(T_z Z\oplus N_{Z/W,z}=T_z W\) is
orientation-preserving; the Poincar\'e dual \(\PD_W([Z])\in H^q(W;\R)\) is the
unique class satisfying
\begin{equation}\label{eq:pd-submfd}
  \int_W \alpha\wedge\PD_W([Z]) \;=\; \int_Z \alpha|_Z
\end{equation}
for all closed \((n-q)\)-forms \(\alpha\in\Omega^{n-q}(W)\). By
\cite[\S6, Proposition~6.24]{BT82}, \(\PD_W([Z])\) is represented by any
compactly supported Thom \(q\)-form \(\tau\) of a tubular neighborhood of
\(Z\subset W\), and its restriction to \(Z\) represents the Euler class
\(e(N_{Z/W})\in H^q(Z;\R)\).

Given \(c\in H^q(V;\R)\) and \(z\in H_p(V;\R)\) (\(p\ge q\)), we define the cap
product \(c\cap z\in H_{p-q}(V;\R)\) by the duality relation
\begin{equation}\label{eq:cap-conv}
  \bigl\langle \alpha,\, c\cap z\bigr\rangle
  \;=\; \bigl\langle \alpha\smile c,\, z\bigr\rangle
  \qquad \text{for all } \alpha\in H^{p-q}(V;\R).
\end{equation}
When \(q=2m\) is even, \(\alpha\smile c=c\smile\alpha\), so both standard
cap-product orderings agree identically.

\subsection{Ruelle--Sullivan foliation cycles}

Let \(V\) be a closed connected oriented smooth \((p+q)\)-manifold with a
\(C^2\) foliation \(\mathcal{F}\) of dimension \(p\) and codimension \(q\),
such that \(T\mathcal{F}\) and \(Q=TV/T\mathcal{F}\) are oriented and the
short exact sequence \(0\to T\mathcal{F}\to TV\to Q\to 0\) is
orientation-preserving. Cover \(V\) by finitely many positively oriented
foliated charts \(U_j\cong P_j\times T_j\) (with plaque coordinates
\(u=(u_1,\dots,u_p)\) orienting \(T\mathcal{F}\) and transverse coordinates
\(y=(y_1,\dots,y_q)\) orienting \(Q\)) and choose a subordinate partition of
unity \(\{\chi_j\}\). For a holonomy-invariant transverse Radon measure
\(\mu\), the \emph{Ruelle--Sullivan \(p\)-current} \cite{RS75,Sul76} is defined
on continuous \(p\)-forms \(\eta\in\Omega^p_{C^0}(V)\) by
\begin{equation}\label{eq:rs-def}
  C_\mu(\eta) \;=\; \sum_j \int_{T_j}
    \left(\int_{P_j\times\{y\}} \chi_j\,\eta\right) d\mu(y).
\end{equation}
Because the plaques \(P_j\times\{y\}\) are \(C^2\) submanifolds, every \(C^1\)
\((p-1)\)-form \(\beta\) restricts to a \(C^1\) form on each plaque and
satisfies \(C_\mu(d\beta)=0\) by Stokes' theorem on plaques (together with
holonomy invariance of \(\mu\), which also ensures independence of the atlas
and partition of unity). Thus \(C_\mu\) defines a homology class
\([C_\mu]\in H_p(V;\R)\), and \(\langle[\xi],[C_\mu]\rangle=C_\mu(\xi)\) holds
for every closed \(C^1\) \(p\)-form \(\xi\) on \(V\). Moreover,
from~\eqref{eq:rs-def} one immediately sees that \(C_\mu\) is an order-\(0\)
current: there exists a constant \(K>0\) depending only on the foliated atlas
and \(\mu\) such that
\begin{equation}\label{eq:rs-order0}
  \bigl|C_\mu(\eta)\bigr| \;\le\; K\,\|\eta\|_{C^0(V)}
  \qquad \text{for all } \eta\in\Omega^p_{C^0}(V).
\end{equation}

\begin{proposition}[Smooth transverse volume forms]\label{prop:rs-smooth}
Suppose \(\omega_{\mathrm{trans}}\in\Omega^q(V)\) is a smooth closed \(q\)-form
annihilating \(T\mathcal{F}\) (that is, \(\iota_X\omega_{\mathrm{trans}}=0\) for
all \(X\in T\mathcal{F}\)) whose restriction to every positively oriented
transversal \(T_j\) is a positive volume form defining the transverse measure
\(\mu\). Then for every continuous \(p\)-form \(\eta\) on \(V\),
\begin{equation}\label{eq:rs-wedge}
  C_\mu(\eta) \;=\; \int_V \eta\wedge\omega_{\mathrm{trans}}.
\end{equation}
In particular, \([C_\mu]=\PD_V([\omega_{\mathrm{trans}}])\) in \(H_p(V;\R)\),
and for \(p=q\) every closed \(q\)-form \(\eta\) representing \(e(Q)\)
satisfies \(\langle e(Q),[C_\mu]\rangle=\int_V \eta\wedge\omega_{\mathrm{trans}}\).
\end{proposition}

\begin{proof}
In an oriented foliated chart \(U_j=P_j\times T_j\) with coordinates
\((u_1,\dots,u_p,y_1,\dots,y_q)\), the condition
\(\iota_{\partial_{u_r}}\omega_{\mathrm{trans}}=0\) gives
\(\omega_{\mathrm{trans}}=f(u,y)\,dy_1\wedge\dots\wedge dy_q\) with \(f>0\).
Since \(d\omega_{\mathrm{trans}}=0\), we have
\(\sum_{r=1}^p (\partial_{u_r}f)\,du_r\wedge dy_1\wedge\dots\wedge dy_q=0\), so
\(\partial_{u_r}f\equiv 0\) for all \(r\); hence \(f=f(y)\) depends only on
\(y\) and \(d\mu(y)=f(y)\,dy_1\cdots dy_q\). Writing
\(\eta=a(u,y)\,du_1\wedge\dots\wedge du_p+(\text{terms containing }dy_r)\), we
have
\[
  \eta\wedge\omega_{\mathrm{trans}}
  \;=\; a(u,y)f(y)\,du_1\wedge\dots\wedge du_p\wedge dy_1\wedge\dots\wedge dy_q,
\]
with sign \(+1\) regardless of the parities of \(p\) and \(q\). Fubini's
theorem on \(P_j\times T_j\) yields
\[
  \int_{U_j}\chi_j\,\eta\wedge\omega_{\mathrm{trans}}
  \;=\; \int_{T_j}\left(\int_{P_j\times\{y\}}\chi_j\,\eta\right)d\mu(y).
\]
Summing over \(j\) gives~\eqref{eq:rs-wedge}.
\end{proof}

\subsection{Flat bundles and functoriality of foliation cycles}

Let \(B\) be a closed connected oriented smooth \(p\)-manifold with universal
cover \(\widetilde{B}\) and \(\Gamma=\pi_1(B,b_0)\) acting on \(\widetilde{B}\)
on the left by deck transformations. Given a homomorphism
\(\rho\colon\Gamma\to\Diff_+^r(F)\) (\(r\ge 2\)) into orientation-preserving
\(C^r\)-diffeomorphisms of a closed connected oriented \(q\)-manifold \(F\),
the \emph{flat \(F\)-bundle} (or \emph{suspension}) is the quotient
\[
  E_\rho \;=\; (\widetilde{B}\times F)/\Gamma,
  \qquad \gamma\cdot(\tilde{b},y) = \bigl(\gamma\tilde{b},\,\rho(\gamma)(y)\bigr),
\]
with projection \(\pi\colon E_\rho\to B\), \([\tilde{b},y]\mapsto[\tilde{b}]\).
The horizontal leaves \(\widetilde{B}\times\{y\}\) descend to a \(C^r\)
foliation \(\mathcal{F}\) transverse to the fibers, whose normal bundle \(Q\)
is canonically oriented-isomorphic to the vertical tangent bundle
\(T_v E_\rho=\ker(d\pi)\).

Any \(\Gamma\)-invariant Borel probability measure \(\mu\) on \(F\) defines a
holonomy-invariant transverse measure for \(\mathcal{F}\) with foliation cycle
\([C_\mu]\in H_p(E_\rho;\R)\). Two elementary pushforward identities will be
used repeatedly:
\begin{enumerate}
\item \(\pi_*[C_\mu]=[B]\in H_p(B;\R)\): for any \(\eta_B\in\Omega^p(B)\),
evaluating \(C_\mu(\pi^*\eta_B)\) in flat charts \(U_j\times F\) gives
\(\int_F (\int_B\eta_B)\,d\mu = \mu(F)\int_B\eta_B = \int_B\eta_B\).
\item On the fiber square \(W=E_\rho\times_B E_\rho=(\widetilde{B}\times F\times F)/\Gamma\)
with diagonal \(\delta\colon E_\rho\hookrightarrow W\),
\(\delta([\tilde{b},x])=[\tilde{b},x,x]\), we have
\(\delta_*[C_\mu]=[C_{\delta_*\mu}]\in H_p(W;\R)\), because \(\delta\) maps
horizontal plaques to horizontal plaques and plaque integrals of
\(\delta^*\eta\) against \(\mu\) equal plaque integrals of \(\eta\) against
\(\delta_*\mu\). Similarly, on the \(k\)-fold fiber product
\(W_k=(\widetilde{B}\times F^k)/\Gamma\) with product measure \(\mu^{\times k}\)
and projections \(q_i\colon W_k\to E_\rho\), we have
\((q_i)_*[C_{\mu^{\times k}}]=[C_\mu]\).
\end{enumerate}

\section{The flux-cup formula for flat symplectic surface bundles}\label{sec:flux-cup}

In this section we prove Theorem~\ref{thm:B}. Throughout, \(h\ge 2\) and
\((\Sigma_h,\omega)\) is a closed connected oriented surface equipped with a
smooth area form \(\omega\) normalized by \(\int_{\Sigma_h}\omega=1\).

We fix the standard surface-group presentation
\[
  \pi_1(\Sigma_g) \;=\; \Bigl\langle a_1,b_1,\dots,a_g,b_g \;\Big|\;
  \prod_{k=1}^g [a_k,b_k]=1 \Bigr\rangle,
  \qquad [a,b] := aba^{-1}b^{-1},
\]
realized by representing \(\Sigma_g\) as the quotient of a counter-clockwise
oriented \(4g\)-gon \(P\) with oriented boundary word \(\prod_{k=1}^g [a_k,b_k]\),
so that the cohomology basis \(\{\alpha_k,\beta_k\}_{k=1}^g\subset H^1(\Sigma_g;\Z)\)
dual to \(\{a_k,b_k\}_{k=1}^g\subset H_1(\Sigma_g;\Z)\) satisfies
\(\langle\alpha_k\smile\beta_l,[\Sigma_g]\rangle=+\delta_{kl}\).

\subsection{Contractibility and smooth triviality}

By the theorems of Earle--Eells \cite{EE69} and Gramain \cite{Gra73}, the
identity component \(\Diff_0(\Sigma_h)\) in the \(C^\infty\) Fr\'echet topology
is contractible for \(h\ge 2\). Let \(\mathcal{V}_1(\Sigma_h)\) denote the
convex space of smooth area forms on \(\Sigma_h\) of total area \(1\). Fix a
background Riemannian metric on \(\Sigma_h\). For any
\(\omega'\in\mathcal{V}_1(\Sigma_h)\), the linear interpolation
\(\omega_t=(1-t)\omega+t\omega'\) consists of area forms with
\(\int_{\Sigma_h}(\omega'-\omega)=0\), and the Hodge-canonical primitive
\(\beta(\omega'):=d^* G(\omega'-\omega)\in\Omega^1(\Sigma_h)\) (where \(G\)
is the Green operator of the Hodge Laplacian) satisfies
\(d\beta(\omega')=\omega'-\omega\), depends linearly and smoothly on
\(\omega'-\omega\), and vanishes identically when \(\omega'=\omega\). Let
\(Y_t(\omega')\) be the time-dependent Moser vector field defined by
\(\iota_{Y_t}\omega_t=-\beta(\omega')\), and let \(\phi_t\) be its flow
started at \(\phi_0=\id\). Then
\[
  \frac{d}{dt}\bigl(\phi_t^*\omega_t\bigr)
  \;=\; \phi_t^*\bigl(d\iota_{Y_t}\omega_t + \omega'-\omega\bigr)
  \;=\; \phi_t^*\bigl(-d\beta(\omega')+d\beta(\omega')\bigr) \;=\; 0,
\]
so the time-\(1\) map \(s(\omega'):=\phi_1\in\Diff_0(\Sigma_h)\) satisfies
\(s(\omega')^*\omega'=\omega\) and \(s(\omega)=\id\) \cite{Mos65}
(equivalently, \(s(\omega')^{-1}\) is a global section of the evaluation map
\(\varphi\mapsto\varphi^*\omega\), continuous in the \(C^\infty\) topology
and smooth in finite-dimensional parameters). Consequently, writing
\(\Symp(\Sigma_h,\omega)\cap\Diff_0(\Sigma_h)\) for the subgroup of
area-preserving diffeomorphisms isotopic to \(\id\) in \(\Diff_0(\Sigma_h)\),
the map
\[
  \bigl(\Symp(\Sigma_h,\omega)\cap\Diff_0(\Sigma_h)\bigr)\times\mathcal{V}_1(\Sigma_h)
  \;\xrightarrow{\;\sim\;}\; \Diff_0(\Sigma_h),
  \qquad (\varphi,\omega')\longmapsto \varphi\circ s(\omega')^{-1},
\]
is a homeomorphism, with inverse
\(\psi\mapsto\bigl(\psi\circ s(\psi^*\omega),\,\psi^*\omega\bigr)\) (indeed,
for \(\omega'=\psi^*\omega\) we have
\((\psi\circ s(\omega'))^*\omega = s(\omega')^*\psi^*\omega = s(\omega')^*\omega' = \omega\),
and \((\varphi\circ s(\omega')^{-1})^*\omega=(s(\omega')^{-1})^*\omega=\omega'\)).
Since \(\Diff_0(\Sigma_h)\) is contractible, its retract
\(\Symp(\Sigma_h,\omega)\cap\Diff_0(\Sigma_h)\) is contractible, hence in
particular path-connected; thus
\(\Symp(\Sigma_h,\omega)\cap\Diff_0(\Sigma_h)=\Symp_0(\Sigma_h,\omega)\) is
\emph{contractible}, and in particular
\(\pi_0(\Symp_0(\Sigma_h,\omega))=0\) and
\(\pi_1(\Symp_0(\Sigma_h,\omega))=0\).

\begin{lemma}[Smooth fiberwise-symplectic trivialization]\label{lem:triv}
Let \(g\ge 1\), \(h\ge 2\), and
\(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\) be a homomorphism.
Lift the \(4g\)-gon \(P\) to a fundamental domain
\(\widetilde{P}\subset\widetilde{\Sigma}_g\). For each \(k=1,\dots,g\), choose
smooth isotopies \(\varphi_k,\vartheta_k\colon[0,1]\to\Symp_0(\Sigma_h,\omega)\)
that are locally constant near \(0\) and \(1\), with
\(\varphi_k(0)=\vartheta_k(0)=\id\), \(\varphi_k(1)=\rho(a_k)\), and
\(\vartheta_k(1)=\rho(b_k)\). Then there exists a smooth bundle diffeomorphism
\(\bar{\Phi}\colon \Sigma_g\times\Sigma_h\xrightarrow{\;\sim\;} E_\rho\)
which restricts on every fiber \(\{b\}\times\Sigma_h\) to a symplectomorphism
preserving \(\omega\), and whose restrictions over the loops \(a_k\) and \(b_k\)
are given by
\[
  \bar{\Phi}\bigl(a_k(t),y\bigr) = \bigl[\tilde{a}_k(t),\,\varphi_k(t)(y)\bigr],
  \qquad
  \bar{\Phi}\bigl(b_k(t),y\bigr) = \bigl[\tilde{b}_k(t),\,\vartheta_k(t)(y)\bigr],
\]
where \(\tilde{a}_k,\tilde{b}_k\colon[0,1]\to\widetilde{\Sigma}_g\) lift \(a_k,b_k\)
starting at the base vertex \(\tilde{v}_0\in\widetilde{P}\).
\end{lemma}

\begin{proof}
Let \(w_0=1\) and \(w_k=\prod_{j=1}^k [a_j,b_j]\in\pi_1(\Sigma_g)\). Define
\(\Psi\colon\partial\widetilde{P}\to\Symp_0(\Sigma_h,\omega)\) along the \(4g\)
oriented boundary edges of \(\widetilde{P}\) as follows: for each handle
\(k=1,\dots,g\) and \(t\in[0,1]\),
\begin{align*}
  \text{edge } a_k \text{ from } w_{k-1}\tilde{v}_0 \text{ to } w_{k-1}a_k\tilde{v}_0:
    &\quad \Psi = \rho(w_{k-1})\,\varphi_k(t),\\
  \text{edge } b_k \text{ from } w_{k-1}a_k\tilde{v}_0 \text{ to } w_{k-1}a_k b_k\tilde{v}_0:
    &\quad \Psi = \rho(w_{k-1}a_k)\,\vartheta_k(t),\\
  \text{edge } a_k^{-1} \text{ from } w_{k-1}a_k b_k\tilde{v}_0 \text{ to } w_{k-1}a_k b_k a_k^{-1}\tilde{v}_0:
    &\quad \Psi = \rho(w_{k-1}a_k b_k a_k^{-1})\,\varphi_k(1-t),\\
  \text{edge } b_k^{-1} \text{ from } w_{k-1}a_k b_k a_k^{-1}\tilde{v}_0 \text{ to } w_k\tilde{v}_0:
    &\quad \Psi = \rho(w_k)\,\vartheta_k(1-t).
\end{align*}
A direct check shows that \(\Psi\) matches at every vertex, starts and ends at
\(\Psi(\tilde{v}_0)=\Psi(w_g\tilde{v}_0)=\id\), and is locally constant on an
interval of length \(r_{\mathrm{v}}>0\) around each vertex. Moreover, for each
pair of identified edges \((a_k,a_k^{-1})\) and \((b_k,b_k^{-1})\), the map
\((p,y)\mapsto[p,\Psi(p)(y)]\in E_\rho\) takes the exact same values on
identified points: on \(a_k^{-1}\) at parameter \(t\), the diagonal deck
relation \([\gamma x,\rho(\gamma)z]=[x,z]\) applied to
\(\gamma=w_{k-1}a_k b_k a_k^{-1}\) gives
\[
  \bigl[w_{k-1}a_k b_k a_k^{-1}\,\tilde{a}_k(1-t),\;
        \rho(w_{k-1}a_k b_k a_k^{-1})\,\varphi_k(1-t)(y)\bigr]
  \;=\; \bigl[\tilde{a}_k(1-t),\;\varphi_k(1-t)(y)\bigr],
\]
which coincides with the image of \(a_k\) at parameter \(1-t\) (where the deck
element \(w_{k-1}\) likewise cancels), and similarly for \((b_k,b_k^{-1})\).

Choose small disjoint closed disks around the \(4g\) corners of \(\widetilde{P}\)
contained within distance \(r_{\mathrm{v}}/2\) of the vertices, and extend
\(\Psi\) to be constant on each corner disk (equal to its vertex value). Take
an inward strip collar along each edge as the lift of a single symmetric
tubular neighborhood of the \(1\)-skeleton in \(\Sigma_g\) (so that identified
sides of each glued edge match smoothly across the edge), of width small enough
relative to \(r_{\mathrm{v}}\) and the interior angles of \(\widetilde{P}\)
that the overlap of any two adjacent edge strips lies inside the corresponding
corner disk, and extend \(\Psi\) constantly in the normal direction along each
edge strip. On every overlap of a corner disk with its adjacent strips, all
three extensions equal the same constant vertex value. Thus \(\Psi\) extends
smoothly to a closed inward collar neighborhood
\(N(\partial\widetilde{P})\subset\widetilde{P}\) and descends to a smooth
fiberwise-symplectic trivialization of \(E_\rho\) over a regular neighborhood
of the \(1\)-skeleton of \(\Sigma_g\).

The complement \(D':=\widetilde{P}\setminus\operatorname{int}(N(\partial\widetilde{P}))\)
is a closed \(2\)-disk. Because \(\pi_1(\Symp_0(\Sigma_h,\omega))=0\), the
boundary loop \(\Psi|_{\partial D'}\) extends continuously to a map
\(D'\to\Symp_0(\Sigma_h,\omega)\subset\Diff_0(\Sigma_h)\), giving a
continuous extension of \(\Psi\) to all of \(\widetilde{P}\) that agrees with
the smooth collar data on \(N(\partial\widetilde{P})\). To smooth the
extension relative to a smaller collar, embed \(\Sigma_h\) in \(\R^d\).
In parameter charts mollify the resulting continuous family of maps into
the linear space \(C^\infty(\Sigma_h,\R^d)\). A finite partition of unity
and a cutoff in the smooth collar give a smooth family unchanged near the
boundary and uniformly close in the fiber \(C^1\) norm. Indeed,
convolution commutes with the fiber derivatives and these derivatives are
continuous in the parameter. Project back by a smooth tubular retraction.
Compactness of the parameter disk and openness of \(\Diff_0(\Sigma_h)\)
in the \(C^1\) topology on smooth maps ensure that the resulting family
\(\widetilde{\Psi}\colon\widetilde{P}\to\Diff_0(\Sigma_h)\) consists of
diffeomorphisms. Applying the
Hodge-canonical Moser map \(s\colon\mathcal{V}_1(\Sigma_h)\to\Diff_0(\Sigma_h)\)
smoothly in the parameter \(p\in\widetilde{P}\) gives
\[
  \Psi(p) \;:=\; \widetilde{\Psi}(p)\circ s\bigl(\widetilde{\Psi}(p)^*\omega\bigr)
  \;\in\; \Symp_0(\Sigma_h,\omega),
\]
which preserves \(\omega\) because
\(\Psi(p)^*\omega = s(\omega')^*\widetilde{\Psi}(p)^*\omega = s(\omega')^*\omega' = \omega\)
for \(\omega'=\widetilde{\Psi}(p)^*\omega\). For
\(p\in N'(\partial\widetilde{P})\) we have \(\widetilde{\Psi}(p)^*\omega=\omega\),
so \(s(\widetilde{\Psi}(p)^*\omega)=s(\omega)=\id\) and \(\Psi(p)\) agrees
identically with the given collar extension. Therefore
\(\bar{\Phi}([p],y)=[p,\Psi(p)(y)]\) defines a smooth fiberwise-symplectic
trivialization \(\bar{\Phi}\colon\Sigma_g\times\Sigma_h\xrightarrow{\;\sim\;} E_\rho\).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:B}}{Theorem B}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let \(\bar{\Phi}\colon\Sigma_g\times\Sigma_h\xrightarrow{\;\sim\;} E_\rho\) be
the smooth fiberwise-symplectic trivialization of Lemma~\ref{lem:triv}. Since
\(\rho(\gamma)^*\omega=\omega\) for all \(\gamma\in\pi_1(\Sigma_g)\), the
pullback \(\widetilde{\omega}=\pr_{\Sigma_h}^*\omega\) on
\(\widetilde{\Sigma}_g\times\Sigma_h\) is \(\Gamma\)-invariant and descends to
a smooth closed \(2\)-form \(\omega_{\mathrm{trans}}\in\Omega^2(E_\rho)\)
annihilating \(T\mathcal{F}\) and restricting to \(\omega\) on every fiber.
Because \(\widetilde{\omega}\) is pulled back from a \(2\)-manifold,
\(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\) pointwise on
\(E_\rho\). By Proposition~\ref{prop:rs-smooth},
\([C_\mu]=\PD_{E_\rho}([\omega_{\mathrm{trans}}])\) and
\[
  \bigl\langle e(T_v E_\rho),[C_\mu]\bigr\rangle
  \;=\; \int_{E_\rho} e(T_v E_\rho)\wedge\omega_{\mathrm{trans}}
  \;=\; \int_{\Sigma_g\times\Sigma_h} \bar{\Phi}^*e(T_v E_\rho)\wedge\bar{\Phi}^*\omega_{\mathrm{trans}}.
\]

\paragraph{Step 1: Pullback of the vertical Euler class.}
Because \(\bar{\Phi}\) is an orientation-preserving bundle diffeomorphism, its
vertical differential induces an oriented vector bundle isomorphism
\(\pr_2^*(T\Sigma_h)\xrightarrow{\;\sim\;} \bar{\Phi}^*(T_v E_\rho)\). By
naturality of the Euler class and the normalization \(\int_{\Sigma_h}\omega=1\),
\begin{equation}\label{eq:e-pullback}
  \bar{\Phi}^*e(T_v E_\rho)
  \;=\; \pr_2^*e(T\Sigma_h)
  \;=\; (2-2h)\,(1\times[\omega])
  \;\in\; H^2(\Sigma_g\times\Sigma_h;\R).
\end{equation}

\paragraph{Step 2: K\"unneth decomposition of \([\bar{\Phi}^*\omega_{\mathrm{trans}}]\).}
Let \([\Sigma_g]^\vee\in H^2(\Sigma_g;\R)\) be the oriented fundamental
cohomology class (\(\langle[\Sigma_g]^\vee,[\Sigma_g]\rangle=1\)). By the
K\"unneth theorem,
\[
  \Omega \;:=\; [\bar{\Phi}^*\omega_{\mathrm{trans}}]
  \;=\; c(\rho)\,([\Sigma_g]^\vee\times 1)
       + \sum_{k=1}^g\bigl(\alpha_k\times\theta_k + \beta_k\times\psi_k\bigr)
       + c_F\,(1\times[\omega])
\]
for uniquely determined scalars \(c(\rho),c_F\in\R\) and classes
\(\theta_k,\psi_k\in H^1(\Sigma_h;\R)\). We evaluate each component by
integrating \(\bar{\Phi}^*\omega_{\mathrm{trans}}\) over the corresponding
\(2\)-cycles:
\begin{itemize}
\item On a fiber \(\{\pt\}\times\Sigma_h\), \(\bar{\Phi}\) restricts to a
symplectomorphism onto a fiber of \(E_\rho\), so
\(c_F=\int_{\{\pt\}\times\Sigma_h}\bar{\Phi}^*\omega_{\mathrm{trans}}=\int_{\Sigma_h}\omega=1\).
\item On the \(2\)-torus \(a_k\times\sigma\) for any smooth loop
\(\sigma\subset\Sigma_h\), Lemma~\ref{lem:triv} gives
\(\bar{\Phi}(a_k(t),y)=[\tilde{a}_k(t),\varphi_k(t)(y)]\). Let
\(X_{k,t}=\bigl(\frac{d}{dt}\varphi_k(t)\bigr)\circ\varphi_k(t)^{-1}\) be the
time-dependent symplectic vector field generating the isotopy \(\varphi_k(t)\).
Since \(\omega_{\mathrm{trans}}\) lifts to \(\pr_{\Sigma_h}^*\omega\), the
pullback of \(\omega_{\mathrm{trans}}\) to \([0,1]_t\times\Sigma_h\) satisfies,
for any \(v\in T_y\Sigma_h\),
\[
  \bigl(\bar{\Phi}^*\omega_{\mathrm{trans}}\bigr)_{(t,y)}(\partial_t,v)
  \;=\; \omega_{\varphi_k(t)(y)}\bigl(X_{k,t}(\varphi_k(t)(y)),\,(d\varphi_k(t))_y v\bigr)
  \;=\; \bigl(\varphi_k(t)^*(\iota_{X_{k,t}}\omega)\bigr)_y(v),
\]
while on vertical vectors \((v_1,v_2)\) it equals \(\varphi_k(t)^*\omega=\omega\).
Hence, on \(S^1_t\times\Sigma_h\),
\begin{equation}\label{eq:mapping-torus-form}
  (\bar{\Phi}|_{a_k\times\Sigma_h})^*\omega_{\mathrm{trans}}
  \;=\; \omega + dt\wedge\varphi_k(t)^*(\iota_{X_{k,t}}\omega).
\end{equation}
Integrating~\eqref{eq:mapping-torus-form} over \(a_k\times\sigma\) with
product orientation \(dt\wedge ds\) and using that \(\varphi_k(t)\) is isotopic
to \(\id\) (hence acts trivially on \(H^1(\Sigma_h;\R)\)) yields
\begin{align*}
  \bigl\langle\theta_k,[\sigma]\bigr\rangle
  &=\int_{a_k\times\sigma}\bar{\Phi}^*\omega_{\mathrm{trans}}
   =\int_0^1\left(\int_\sigma \varphi_k(t)^*(\iota_{X_{k,t}}\omega)\right)dt\\
  &=\int_0^1\bigl\langle[\iota_{X_{k,t}}\omega],[\sigma]\bigr\rangle\,dt
   =\bigl\langle\Flux(\rho(a_k)),[\sigma]\bigr\rangle .
\end{align*}
Thus \(\theta_k=\Flux(\rho(a_k))\), and the same calculation along
\(b_k\times\sigma\) yields \(\psi_k=\Flux(\rho(b_k))\).
\end{itemize}

\paragraph{Step 3: Determination of \(c(\rho)\) from \(\omega_{\mathrm{trans}}^2\equiv 0\).}
Since \(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\), we have
\(\int_{\Sigma_g\times\Sigma_h}\Omega\smile\Omega=0\). Expanding \(\Omega\smile\Omega\)
in the product orientation \([\Sigma_g]\times[\Sigma_h]\):
\begin{itemize}
\item the \((2,0)\smile(0,2)\) and \((0,2)\smile(2,0)\) terms contribute
\(2 c(\rho)\);
\item for each \(k,l\in\{1,\dots,g\}\), the Koszul sign for degree-\(1\) classes gives
\[
  (\alpha_k\times\theta_k)\smile(\beta_l\times\psi_l)
  \;=\; -\,(\alpha_k\smile\beta_l)\times(\theta_k\smile\psi_l),
\]
and likewise
\[
  (\beta_l\times\psi_l)\smile(\alpha_k\times\theta_k)
  \;=\; -\,(\beta_l\smile\alpha_k)\times(\psi_l\smile\theta_k)
  \;=\; -\,(\alpha_k\smile\beta_l)\times(\theta_k\smile\psi_l),
\]
while \(\alpha_k\smile\alpha_l=0\) and \(\beta_k\smile\beta_l=0\) in
\(H^2(\Sigma_g;\R)\). Integrating over \(\Sigma_g\times\Sigma_h\) using
\(\langle\alpha_k\smile\beta_l,[\Sigma_g]\rangle=+\delta_{kl}\) gives
\(-2\sum_{k=1}^g\int_{\Sigma_h}\theta_k\wedge\psi_k\).
\end{itemize}
Therefore \(2c(\rho)-2\sum_{k=1}^g\int_{\Sigma_h}\theta_k\wedge\psi_k=0\),
that is,
\begin{equation}\label{eq:c-rho}
  c(\rho) \;=\; \sum_{k=1}^g\int_{\Sigma_h}
    \Flux\bigl(\rho(a_k)\bigr)\wedge\Flux\bigl(\rho(b_k)\bigr).
\end{equation}
Combining~\eqref{eq:e-pullback} and~\eqref{eq:c-rho} yields~\eqref{eq:flux-cup}:
\[
  \bigl\langle e(T_v E_\rho),[C_\mu]\bigr\rangle
  \;=\; \int_{\Sigma_g\times\Sigma_h} (2-2h)(1\times[\omega])\wedge\Omega
  \;=\; (2-2h)\,c(\rho).
\]

\paragraph{Step 4: The universal class and the torus base.}
On any flat \(\Symp_0(\Sigma_h,\omega)\)-bundle \(\pi\colon E_\rho\to B\), the
unit-area transverse symplectic class \(w=[\omega_{\mathrm{trans}}]\in H^2(E_\rho;\R)\)
satisfies \(\pi_!(w)=1\) and \(\pi_!(w^2)=0\) (the latter following from
\(\omega_{\mathrm{trans}}^2\equiv 0\)). In
\cite[\S3, Lemma~7, and Proposition~8]{KM07} (see also \cite{KM05}), Kotschick
and Morita define the universal transverse symplectic class
\(v\in H^2(E\Symp_0(\Sigma_h,\omega)^\delta;\R)\) with fiber area \(2h-2\), so
\(v=(2h-2)w\) holds directly by definition, and determine its K\"unneth
decomposition as
\(v=(2h-2)[\omega]+[\Flux_{\mathrm{KM}}]+\frac{1}{2h-2}\tilde{\omega}_0\)
(where \([\omega]\), \([\Flux_{\mathrm{KM}}]\), and \(\tilde{\omega}_0\) are
the classes of \cite{KM07}). On every surface base \(B=\Sigma_g\), we have
\(\langle\pi_!(e\cdot w),[\Sigma_g]\rangle=\int_{E_\rho}e\wedge\omega_{\mathrm{trans}}\).
Fix the standard inhomogeneous bar-resolution convention in which the
counter-clockwise fundamental class \([\Sigma_g]\) pushes forward under
\(\Flux\circ\rho\) to the class in
\(H_2(H^1(\Sigma_h;\R)^\delta;\Z)\cong\Lambda^2_{\Z}H^1(\Sigma_h;\R)\)
represented by the \(2\)-cycle
\(\sum_{k=1}^g\bigl([\theta_k\mid\psi_k]-[\psi_k\mid\theta_k]\bigr)\)
(with \(\theta_k=\Flux(\rho(a_k))\), \(\psi_k=\Flux(\rho(b_k))\)), so that
\(\langle\Flux^*(\Omega_{H^1}),\rho_*[\Sigma_g]\rangle=c(\rho)\) with exact
sign \(+1\). Because every integral homology class in
\(H_2(\Symp_0(\Sigma_h,\omega)^\delta;\Z)\cong\Omega_2^{\SO}(B\Symp_0(\Sigma_h,\omega)^\delta)\)
is represented by a closed oriented surface
\(\Sigma_g\to B\Symp_0(\Sigma_h,\omega)^\delta\) (i.e., a homomorphism
\(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\)), two classes in
\(H^2(\Symp_0(\Sigma_h,\omega)^\delta;\R)\cong\mathrm{Hom}(H_2;\R)\) coincide
if and only if they agree on all surface-group representations. Hence
\eqref{eq:flux-cup} identifies \(\pi_!(e\cdot w)=\frac{1}{2h-2}\pi_!(e\cdot v)\)
in \(H^2(\Symp_0(\Sigma_h,\omega)^\delta;\R)\) with
\((2-2h)\,\Flux^*(\Omega_{H^1})\), where
\(\Omega_{H^1}\in H^2(H^1(\Sigma_h;\R)^\delta;\R)\) is the class defined in
Theorem~\ref{thm:B}(2).

Finally, when \(g=1\) (\(B=T^2\)), a homomorphism
\(\rho\colon\pi_1(T^2)=\Z^2\to\Symp_0(\Sigma_h,\omega)\) is simply a commuting
pair \(\phi=\rho(a_1)\), \(\psi=\rho(b_1)\) in \(\Symp_0(\Sigma_h,\omega)\).
Since \(2-2h\neq 0\) for \(h\ge 2\), formula~\eqref{eq:flux-cup} gives
\(\langle e(T_v E_\rho),[C_\mu]\rangle=0\iff\int_{\Sigma_h}\Flux(\phi)\wedge\Flux(\psi)=0\),
and the vanishing of \(\Flux(\phi)\smile\Flux(\psi)\) for all commuting pairs
\(\phi,\psi\in\Symp_0(\Sigma_h,\omega)\) (\(h\ge 2\)) is precisely
\cite[Theorem~1.1]{KKMM23}.
\end{proof}

\section{Minimal uniquely ergodic counterexamples to Problem~F.5.1}\label{sec:counterexample}

We first construct a finite family of Hamiltonian diffeomorphisms
generating a minimal uniquely ergodic action on a closed symplectic
surface. We then use this family in the proof of Theorem~\ref{thm:A}.

\subsection{A finitely generated Hamiltonian action}

\begin{lemma}[Minimal uniquely ergodic Darboux translations]\label{lem:minimal-ue}
Let \((\Sigma,\omega)\) be a closed connected oriented symplectic surface with
\(\int_\Sigma\omega=1\). There exists a finite subset
\(\{\tilde{f}_1,\dots,\tilde{f}_{4r}\}\subset\Ham(\Sigma,\omega)\) generating
a subgroup \(G_0\le\Ham(\Sigma,\omega)\) such that:
\begin{enumerate}
\item every \(G_0\)-orbit in \(\Sigma\) is dense in \(\Sigma\) (minimality);
\item \(\mu=\omega\) is the unique \(G_0\)-invariant Borel probability
measure on \(\Sigma\) (unique ergodicity).
\end{enumerate}
\end{lemma}

\begin{proof}
By Darboux's theorem and compactness of \(\Sigma\), choose finitely many
symplectic embeddings \(\iota_i\colon D(R_i)\hookrightarrow\Sigma\)
(\(i=1,\dots,r\)), where \(D(R)=\{z=(x,y)\in\R^2:|z|<R\}\) and
\(\iota_i^*\omega=dx\wedge dy\), such that the smaller open disks
\(U_i:=\iota_i(D(R_i/4))\) already cover \(\Sigma\).

For each \(i\in\{1,\dots,r\}\), choose a smooth cutoff function
\(\chi_i\colon[0,\infty)\to[0,1]\) with \(\chi_i(s)=1\) for
\(s\le\tfrac{3}{4}R_i\) and \(\chi_i(s)=0\) for \(s\ge\tfrac{7}{8}R_i\).
Define two smooth compactly supported Hamiltonians \(H_{i,1},H_{i,2}\in C^\infty(\Sigma)\)
supported in \(\iota_i(D(R_i))\) by
\[
  (H_{i,1}\circ\iota_i)(x,y) \;=\; \chi_i\bigl(\sqrt{x^2+y^2}\bigr)\,y,
  \qquad
  (H_{i,2}\circ\iota_i)(x,y) \;=\; -\,\chi_i\bigl(\sqrt{x^2+y^2}\bigr)\,x.
\]
Using the convention \(\iota_{X_H}\omega=dH\) with \(\omega=dx\wedge dy\), we
have \(dH_{i,1}=dy=\iota_{\partial_x}(dx\wedge dy)\) and
\(dH_{i,2}=-dx=\iota_{\partial_y}(dx\wedge dy)\) throughout the inner disk
\(D(\tfrac{3}{4}R_i)\). Hence the autonomous Hamiltonian flows
\(\phi_{H_{i,1}}^t,\phi_{H_{i,2}}^t\in\Ham(\Sigma,\omega)\) restrict to pure
coordinate translations \((x,y)\mapsto(x+t,y)\) and \((x,y)\mapsto(x,y+t)\)
whenever the straight segment from the initial point to the final point lies in
\(D(\tfrac{3}{4}R_i)\).

Fix an irrational number \(\lambda_{\mathrm{irr}}\in\R\setminus\Q\) (for
instance \(\lambda_{\mathrm{irr}}=\sqrt{2}-1\)), and define \(4r\) generators
in \(\Ham(\Sigma,\omega)\) by
\[
  f_{i,1} = \phi_{H_{i,1}}^{1},\qquad
  f'_{i,1} = \phi_{H_{i,1}}^{\lambda_{\mathrm{irr}}},\qquad
  f_{i,2} = \phi_{H_{i,2}}^{1},\qquad
  f'_{i,2} = \phi_{H_{i,2}}^{\lambda_{\mathrm{irr}}}
  \qquad (i=1,\dots,r),
\]
enumerated in any fixed order as \(\{\tilde{f}_1,\dots,\tilde{f}_{4r}\}\).
Let \(G_0\le\Ham(\Sigma,\omega)\) be the subgroup they generate. Because
\(\{\phi_{H_{i,1}}^t\}_{t\in\R}\) and \(\{\phi_{H_{i,2}}^t\}_{t\in\R}\) are
globally defined one-parameter subgroups of \(\Ham(\Sigma,\omega)\), we have
the exact group identities
\begin{equation}\label{eq:flow-group}
  (f_{i,1})^{n_1}(f'_{i,1})^{m_1} \;=\; \phi_{H_{i,1}}^{n_1+m_1\lambda_{\mathrm{irr}}},
  \qquad
  (f_{i,2})^{n_2}(f'_{i,2})^{m_2} \;=\; \phi_{H_{i,2}}^{n_2+m_2\lambda_{\mathrm{irr}}}
\end{equation}
on all of \(\Sigma\) for all \(n_1,m_1,n_2,m_2\in\Z\), regardless of the sizes
of the integers.

\emph{Minimality.} Let \(z\in\Sigma\) and set \(K=\overline{G_0\cdot z}\).
Suppose \(K\cap U_i\neq\emptyset\), and pick
\(w_0=\iota_i(x_0,y_0)\in K\cap U_i\). For any target point
\(w=\iota_i(x,y)\in U_i\), both \((x_0,y_0)\) and \((x,y)\) lie in
\(D(R_i/4)\), so every point on the horizontal segment from \((x_0,y_0)\) to
\((x,y_0)\) and on the vertical segment from \((x,y_0)\) to \((x,y)\) has
radius strictly less than \(\sqrt{(R_i/4)^2+(R_i/4)^2}=\frac{\sqrt{2}}{4}R_i<\frac{3}{4}R_i\).
Because \(\lambda_{\mathrm{irr}}\notin\Q\), the additive subgroup
\(\Lambda=\Z+\lambda_{\mathrm{irr}}\Z\) is dense in \(\R\). Choosing
\(t_1\in\Lambda\) sufficiently close to \(x-x_0\) and \(t_2\in\Lambda\)
sufficiently close to \(y-y_0\), the L-shaped trajectory remains inside
\(D(\tfrac{3}{4}R_i)\), so by~\eqref{eq:flow-group} the element
\(\phi_{H_{i,2}}^{t_2}\circ\phi_{H_{i,1}}^{t_1}\in G_0\) maps \(w_0\) to
\(\iota_i(x_0+t_1,y_0+t_2)\to w\). Since \(K\) is closed and
\(G_0\)-invariant, \(w\in K\). Thus \(K\cap U_i\neq\emptyset\) implies
\(U_i\subset K\). Consequently \(K\) is a nonempty open and closed subset of
the connected surface \(\Sigma\), so \(K=\Sigma\).

\emph{Unique ergodicity.} Let \(\nu\) be any \(G_0\)-invariant Borel
probability measure on \(\Sigma\), and let \(\nu_i=(\iota_i^{-1})_*(\nu|_{U_i})\)
be its restriction to \(D(R_i/4)\). Take any open square \(J\Subset D(R_i/4)\)
and let \(\sigma_0>0\) be small enough that
\(\overline{J}+[-\sigma_0,\sigma_0]^2\subset D(R_i/4)\). For every
\(v=(t_1,t_2)\in\Lambda^2\cap(-\sigma_0,\sigma_0)^2\) and every
\(u\in C_c^\infty(J)\), the element
\(\tau_v:=\phi_{H_{i,2}}^{t_2}\circ\phi_{H_{i,1}}^{t_1}\in G_0\) maps
\(\iota_i(J-v)\subset U_i\) onto \(\iota_i(J)\subset U_i\) via
\(z\mapsto z+v\), so \(G_0\)-invariance of \(\nu\) gives
\[
  \int_{D(R_i/4)} u(z-v)\,d\nu_i(z) \;=\; \int_{D(R_i/4)} u(z)\,d\nu_i(z).
\]
Since \(\nu_i\) is finite and \(u\in C_c^\infty(J)\) is uniformly continuous,
the left-hand side depends continuously on \(v\in(-\sigma_0,\sigma_0)^2\). By
density of \(\Lambda^2\) in \(\R^2\), the identity holds for \emph{all}
\(v\in(-\sigma_0,\sigma_0)^2\). Differentiating with respect to \(v_1\) and
\(v_2\) at \(v=0\) yields
\[
  \int_J \frac{\partial u}{\partial x}\,d\nu_i \;=\; 0,
  \qquad
  \int_J \frac{\partial u}{\partial y}\,d\nu_i \;=\; 0
  \qquad \text{for all } u\in C_c^\infty(J).
\]
Thus \(\nabla\nu_i=0\) in the sense of distributions on \(J\). Convolving with
a standard smooth mollifier kernel \(K_\epsilon\) gives smooth functions
\(\nu_i*K_\epsilon\) with vanishing gradient on any smaller open square
\(J'\Subset J\), hence constant \(c_\epsilon\) on \(J'\); letting
\(\epsilon\to 0^+\) yields \(\nu_i|_{J'}=c_{J'}\,dx\,dy\) for a constant
\(c_{J'}\ge 0\). Covering \(D(R_i/4)\) by overlapping squares shows
\(\nu|_{U_i}=c_i\,\omega|_{U_i}\) for a single constant \(c_i\ge 0\) on all of
\(U_i\). Whenever \(U_i\cap U_j\neq\emptyset\), the nonempty open overlap
forces \(c_i=c_j\); by connectedness of \(\Sigma\), \(c_i\equiv c\), and the
normalization \(\nu(\Sigma)=1=\omega(\Sigma)\) forces \(c=1\), i.e.,
\(\nu=\omega\).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem A}}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Fix \(h\ge 2\) and \(\lambda\in\R\setminus\{0\}\), and equip \(\Sigma_h\) with
a smooth area form \(\omega\) of total area \(\int_{\Sigma_h}\omega=1\).

\paragraph{Step 1: Dual-flux symplectomorphisms \(f_1,g_1\).}
Choose two smooth closed \(1\)-forms \(\tilde{\theta}_1,\tilde{\psi}_1\in\Omega^1(\Sigma_h)\)
such that \(\int_{\Sigma_h}\tilde{\theta}_1\wedge\tilde{\psi}_1=\lambda\).
(Concretely, choose two simple closed curves \(C_1,C_2\subset\Sigma_h\)
intersecting transversely at a single point, with collar annuli intersecting in
a Darboux square \(S=[-r_0,r_0]^2\) where \(\omega|_S=dx\wedge dy\); taking a
smooth bump \(\kappa_{\mathrm{bump}}\in C_c^\infty((-r_0,r_0))\) with
\(\int_{-r_0}^{r_0}\kappa_{\mathrm{bump}}=1\), set
\(\tilde{\theta}_1=\lambda\kappa_{\mathrm{bump}}(y)\,dy\) on the collar of
\(C_1\) and \(\tilde{\psi}_1=-\kappa_{\mathrm{bump}}(x)\,dx\) on the collar of
\(C_2\), extended by \(0\) outside the collars. Then
\(\int_{\Sigma_h}\tilde{\theta}_1\wedge\tilde{\psi}_1=\lambda\).) Because
\(\omega\) is nondegenerate, there exist unique smooth vector fields
\(X_1,X_2\) on \(\Sigma_h\) satisfying \(\iota_{X_1}\omega=\tilde{\theta}_1\)
and \(\iota_{X_2}\omega=\tilde{\psi}_1\). Since \(\tilde{\theta}_1\) and
\(\tilde{\psi}_1\) are closed, Cartan's formula gives
\(\mathcal{L}_{X_1}\omega=d\tilde{\theta}_1=0\) and
\(\mathcal{L}_{X_2}\omega=d\tilde{\psi}_1=0\). Set
\[
  f_1 \;:=\; \exp(X_1), \qquad g_1 \;:=\; \exp(X_2) \;\in\; \Symp_0(\Sigma_h,\omega).
\]
Directly from the definition of flux along the autonomous isotopies
\(\exp(tX_1)\) and \(\exp(tX_2)\) (and because \(\pi_1(\Symp_0(\Sigma_h,\omega))=0\)
for \(h\ge 2\)), we have \(\Flux(f_1)=[\tilde{\theta}_1]\) and
\(\Flux(g_1)=[\tilde{\psi}_1]\).

\paragraph{Step 2a: Completing the surface relation.}
Because \(\pi_1(\Symp_0(\Sigma_h,\omega))=0\) for \(h\ge 2\), the flux
subgroup vanishes and Banyaga's characterization of Hamiltonian isotopies
\cite{Ban78}, \cite[Theorem~10.2.5]{MS17} yields a short exact sequence of
groups:
\[
  1 \;\longrightarrow\; \Ham(\Sigma_h,\omega)
    \;\longrightarrow\; \Symp_0(\Sigma_h,\omega)
    \;\xrightarrow{\;\Flux\;}\; H^1(\Sigma_h;\R)
    \;\longrightarrow\; 0.
\]
Since \(H^1(\Sigma_h;\R)\) is abelian, \(\Flux([f_1,g_1])=0\), so
\([f_1,g_1]\in\Ham(\Sigma_h,\omega)\). By Banyaga's simplicity theorem
\cite[\S II.6]{Ban78}, \cite[Chapter~4]{Ban97}, the non-abelian group
\(\Ham(\Sigma_h,\omega)\) is simple, hence perfect:
\([\Ham(\Sigma_h,\omega),\Ham(\Sigma_h,\omega)]=\Ham(\Sigma_h,\omega)\).
Thus there exist a finite integer \(m_0\ge 1\) (depending on \(h\) and
\(\lambda\)) and elements
\(u_1,v_1,\dots,u_{m_0},v_{m_0}\in\Ham(\Sigma_h,\omega)\) such that
\[
  [f_1,g_1]\prod_{j=1}^{m_0}[u_j,v_j] \;=\; \id_{\Sigma_h}.
\]
Already at this stage, setting \(g_0:=1+m_0\) and defining
\(\rho_0\colon\pi_1(\Sigma_{g_0})\to\Symp_0(\Sigma_h,\omega)\) by
\((a_1,b_1)\mapsto(f_1,g_1)\) and \((a_{1+j},b_{1+j})\mapsto(u_j,v_j)\)
(\(1\le j\le m_0\)) produces a smooth flat bundle
\(E_{\rho_0}\cong\Sigma_{g_0}\times\Sigma_h\) with smooth atomless transverse
area measure \(\mu=\omega\) and
\(\langle e(Q),[C_\mu]\rangle=\lambda(2-2h)\neq 0\) by Theorem~\ref{thm:B}(1).

\paragraph{Step 2b: Minimality and unique ergodicity.}
To eliminate all compact leaves and enforce unique ergodicity as required by
Theorem~\ref{thm:A}(1)--(2), let
\(\{\tilde{f}_1,\dots,\tilde{f}_{4r}\}\subset\Ham(\Sigma_h,\omega)\) be the
finite generating set of Lemma~\ref{lem:minimal-ue} for \((\Sigma_h,\omega)\).
Set \(g:=1+m_0+4r\), and define a homomorphism
\(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\) on standard surface
generators by
\begin{align*}
  \rho(a_1) &= f_1, & \rho(b_1) &= g_1,\\
  \rho(a_{1+j}) &= u_j, & \rho(b_{1+j}) &= v_j && (1\le j\le m_0),\\
  \rho(a_{1+m_0+\ell}) &= \tilde{f}_\ell, & \rho(b_{1+m_0+\ell}) &= \id_{\Sigma_h} && (1\le \ell\le 4r).
\end{align*}
Since \([\tilde{f}_\ell,\id]=\id\), the surface relation
\(\prod_{k=1}^g[\rho(a_k),\rho(b_k)]=\id\) holds identically.

Consider the flat bundle \(E_\rho=\widetilde{\Sigma}_g\times_\rho\Sigma_h\to\Sigma_g\)
with its horizontal \(C^\infty\) foliation \(\mathcal{F}\).
\begin{itemize}
\item Every leaf of \(\mathcal{F}\) intersects a fixed fiber \(\Sigma_h\) in a
\(\rho(\pi_1(\Sigma_g))\)-orbit, which contains a \(G_0\)-orbit and is
therefore dense in \(\Sigma_h\) by Lemma~\ref{lem:minimal-ue}(1). Hence every
leaf of \(\mathcal{F}\) is dense in \(E_\rho\), so \(\mathcal{F}\) is minimal
and has no compact leaves.
\item Every holonomy-invariant transverse Radon measure \(\nu\) on \(\mathcal{F}\)
normalized to total mass \(1\) on a complete fiber transversal is a
\(\rho(\pi_1(\Sigma_g))\)-invariant (hence \(G_0\)-invariant) Borel probability
measure on \(\Sigma_h\). By Lemma~\ref{lem:minimal-ue}(2), \(\nu=\omega=\mu\).
Hence \(\mathcal{F}\) is uniquely ergodic, with smooth atomless transverse
probability measure \(\mu\).
\item Since \(u_j,v_j,\tilde{f}_\ell,\id\in\Ham(\Sigma_h,\omega)=\ker(\Flux)\),
all handles \(k\ge 2\) contribute zero to~\eqref{eq:flux-cup}. By
Theorem~\ref{thm:B}(1), \(E_\rho\cong\Sigma_g\times\Sigma_h\) smoothly (so
\(\sigma(E_\rho)=0\)), \(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\)
gives \([C_\mu]\cdot[C_\mu]=0\), and
\[
  \bigl\langle e(Q),[C_\mu]\bigr\rangle
  \;=\; (2-2h)\int_{\Sigma_h}\Flux(f_1)\wedge\Flux(g_1)
  \;=\; \lambda(2-2h) \;\neq\; 0.
\]
\end{itemize}
This proves parts (1)--(3) of Theorem~\ref{thm:A} in the base case \(p=q=2\).

\paragraph{Step 3: Higher even codimensions \(q=2m\) and leaf dimensions \(p\ge q\).}
For \(m\ge 1\) and \(k=p-2m\ge 0\), choose any closed connected oriented smooth
\(k\)-manifold \(N^k\) (taking \(N^0=\{\pt\}\) when \(k=0\)), and set
\[
  V \;:=\; (E_\rho)^m \times N^k,
\]
equipped with the product \(C^\infty\) foliation \(\mathcal{F}_{m,k}\) whose
leaves are \(L_1\times\dots\times L_m\times N^k\), where each \(L_i\) is a leaf
of \(\mathcal{F}\) on \(E_\rho\). Then \(\dim\mathcal{F}_{m,k}=2m+k=p\),
\(\operatorname{codim}\mathcal{F}_{m,k}=2m=q\), and both \(T\mathcal{F}_{m,k}\)
and \(Q_{m,k}=\bigoplus_{i=1}^m\pr_i^* Q\) are oriented (with all block
reorderings of orientations having sign \(+1\) because each factor of \(E_\rho\)
and \(Q\) is even-dimensional).

\begin{itemize}
\item \emph{Minimality:} Each leaf \(L_1\times\dots\times L_m\times N^k\) is
dense in \((E_\rho)^m\times N^k\) because each \(L_i\) is dense in \(E_\rho\).
In particular, \(\mathcal{F}_{m,k}\) has no compact leaves.
\item \emph{Unique ergodicity:} A complete transversal to \(\mathcal{F}_{m,k}\)
is \((\Sigma_h)^m\) with holonomy group \(\rho(\pi_1(\Sigma_g))^m\) acting
independently on each factor. If \(\nu\) is an invariant probability on
\((\Sigma_h)^m\) and \(A\subset(\Sigma_h)^{m-1}\) is Borel, the finite
measure \(D\mapsto\nu(D\times A)\) on the first factor is invariant under
\(G_0\). Lemma~\ref{lem:minimal-ue} gives
\(\nu(D\times A)=\omega(D)\nu(\Sigma_h\times A)\). The remaining marginal
is invariant under \(G_0^{m-1}\), so induction yields
\(\nu=\omega^{\times m}\).
\item \emph{Non-vanishing average transverse Euler class:} By the Whitney
product formula for Euler classes,
\[
  e(Q_{m,k}) \;=\; e(Q)^{\times m}\times 1 \;\in\; H^{2m}\bigl((E_\rho)^m\times N^k;\R\bigr).
\]
The smooth transverse \(2m\)-form
\(\omega_{\mathrm{trans}}^{(m,k)}=\omega_{\mathrm{trans}}^{\times m}\times 1\)
represents \(\PD_V([C_{\mu_{m,k}}])\) by Proposition~\ref{prop:rs-smooth}, so
\([C_{\mu_{m,k}}]=[C_\mu]^{\times m}\times[N^k]\in H_{2m+k}(V;\R)\). For every
cohomology class \(\alpha\in H^k(V;\R)\), let \(\alpha_0\in H^k(N^k;\R)\) be
the K\"unneth component in \(H^0((E_\rho)^m;\R)\otimes H^k(N^k;\R)\). Since
\(e(Q)^{\times m}\in H^{2m}((E_\rho)^m;\R)\) has even degree and top degree on
the \(2m\)-cycle \([C_\mu]^{\times m}\),
\[
  \bigl\langle\alpha,\, e(Q_{m,k})\cap[C_{\mu_{m,k}}]\bigr\rangle
  \;=\; \bigl\langle e(Q),[C_\mu]\bigr\rangle^m\cdot\bigl\langle\alpha_0,[N^k]\bigr\rangle
  \;=\; \bigl(\lambda(2-2h)\bigr)^m\cdot\bigl\langle\alpha,\,[\pt]\times[N^k]\bigr\rangle.
\]
Therefore \(e(Q_{m,k})\cap[C_{\mu_{m,k}}]=(\lambda(2-2h))^m([\pt]\times[N^k])\neq 0\)
in \(H_k(V;\R)\).
\end{itemize}
\end{proof}

\subsection{Linear genus bound and asymptotic minimal base genus}\label{subsec:genus-bound}

In Theorem~\ref{thm:A}, the base genus \(g\ge 2\) depends on both the fiber
genus \(h\) and the target flux pairing \(\lambda\in\R\setminus\{0\}\). We now
show that this dependence on \(\lambda\) is unavoidable: for every fixed fiber
genus \(h\ge 2\), the average transverse Euler number of flat
\(\Symp_0(\Sigma_h,\omega)\)-bundles over \(\Sigma_g\) satisfies a
Milnor--Wood-type linear bound in \(g-1\), and the minimal base genus grows
linearly in \(|\lambda|\).

Throughout this subsection, fix \(h\ge 2\) and a smooth area form \(\omega\) on
\(\Sigma_h\) with \(\int_{\Sigma_h}\omega=1\), and abbreviate
\[
  \mathcal{G} \;:=\; \Symp_0(\Sigma_h,\omega), \qquad
  \mathcal{K} \;:=\; \Ham(\Sigma_h,\omega), \qquad
  \mathcal{H} \;:=\; H^1(\Sigma_h;\R),
\]
so that contractibility of \(\mathcal{G}\) (Section~\ref{sec:flux-cup}) and
Banyaga's theorem \cite{Ban78,Ban97} yield the short exact sequence of discrete
groups
\begin{equation}\label{eq:mw-ses}
  1 \;\longrightarrow\; \mathcal{K}^\delta \;\xrightarrow{\;i\;}\; \mathcal{G}^\delta
    \;\xrightarrow{\;\Flux\;}\; \mathcal{H}^\delta \;\longrightarrow\; 0.
\end{equation}
By Theorem~\ref{thm:B}(1)--(2), \eqref{eq:c-rho}, and the bar-resolution
convention fixed in Step~4 of the proof of Theorem~\ref{thm:B}, every
homomorphism \(\rho\colon\pi_1(\Sigma_g)\to\mathcal{G}\) (\(g\ge 1\)) satisfies
\(\langle e(T_v E_\rho),[C_\mu]\rangle=(2-2h)\,c(\rho)\) with
\(c(\rho)=\langle\Flux^*(\Omega_{H^1}),\rho_*[\Sigma_g]\rangle\). For
\(\lambda\in\R\setminus\{0\}\), define the \emph{minimal base genus}
\[
  g_{\min}(h,\lambda)
  \;:=\; \min\Bigl\{\, g\ge 1 \;\Big|\;
    \exists\,\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)
    \text{ with } c(\rho)=\lambda \,\Bigr\}.
\]
By Moser's theorem \cite{Mos65}, any two unit-area forms \(\omega,\omega'\) on
\(\Sigma_h\) satisfy \(\psi^*\omega'=\omega\) for some
\(\psi\in\Diff_0(\Sigma_h)\); conjugation by \(\psi\) is a topological group
isomorphism
\(\Symp_0(\Sigma_h,\omega)\xrightarrow{\sim}\Symp_0(\Sigma_h,\omega')\)
intertwining \(\Flux\) (since \(\psi\) acts trivially on \(\mathcal{H}\)).
Hence \(g_{\min}(h,\lambda)\) depends only on \(h\) and \(\lambda\) (given the
normalization \(\int_{\Sigma_h}\omega=1\)), and \(g_{\min}(h,\lambda)<\infty\)
by Theorem~\ref{thm:A}. Let \(g_{\min}^{\mathrm{ue}}(h,\lambda)\) denote
the least genus with the same pairing and a minimal uniquely ergodic
suspension. Starting with a representation of genus \(g_{\min}(h,\lambda)\),
we can append the handles of Step~2b. This gives
\[
  g_{\min}(h,\lambda)\le g_{\min}^{\mathrm{ue}}(h,\lambda)
  \le g_{\min}(h,\lambda)+4r .
\]

We use the comparison map
\(c_{\mathcal G}\colon H^2_b(\mathcal G^\delta;\R)\to H^2(\mathcal G^\delta;\R)\).
Kawasaki, Kimura, Maruyama, Matsushita and Mimura proved that its image
contains a nonzero class inflated from \(\mathcal H^\delta\)
\cite[Theorem~2.6(1)]{KKMMM25a}. Their commutator formula
\cite[Theorem~1.2]{KKMMM25b} identifies the relevant pairing. We include
the short cochain argument to fix the sign and the factor of two.

\begin{lemma}[A bounded lift of the flux pairing]\label{lem:py-ident}
Let \(\mu_P\) be Py's Calabi quasimorphism \cite{Py06} in the normalization
of \cite{KKMMM25b}, with defect \(D=D(\mu_P)\). There is a class
\(u_0\in H^2_b(\mathcal G^\delta;\R)\) such that
\[
  c_{\mathcal G}(u_0)=\Flux^*(\Omega_{H^1}),\qquad \|u_0\|\le D .
\]
\end{lemma}

\begin{proof}
Choose a set-theoretic section \(s\) of \(\Flux\) with \(s(0)=\id\).
Write \(x=n(x)s(\Flux(x))\) with \(n(x)\in\mathcal K\) and put
\(\widetilde\mu(x)=\mu_P(n(x))\). For \(v,w\in\mathcal H\) set
\[
  a(v,w)=s(v)s(w)s(v+w)^{-1},\qquad A(v,w)=-\mu_P(a(v,w)).
\]
For \(v=\Flux(x)\), \(w=\Flux(y)\), the identity
\(n(xy)=n(x)s(v)n(y)s(v)^{-1}a(v,w)\) and conjugation invariance of
\(\mu_P\) give
\[
  \|\delta\widetilde\mu-\Flux^* A\|_\infty\le 2D
\]
with \(\delta f(x,y)=f(x)+f(y)-f(xy)\). Surjectivity of \(\Flux\)
implies that \(\delta A\) is bounded. Since \(\mathcal H^\delta\) is
amenable, \(H^3_b(\mathcal H^\delta;\R)=0\), so \(\delta A=\delta b\)
for a bounded \(2\)-cochain \(b\). Thus \(L=A-b\) is a cocycle and
\[
  \beta=\delta\widetilde\mu-\Flux^*L
\]
is a bounded cocycle with ordinary class \(-\Flux^*[L]\).

Now \(a(v,w)a(w,v)^{-1}=[s(v),s(w)]\). The defect inequality and
\cite[Theorem~1.2]{KKMMM25b} imply
\[
  \left|L(v,w)-L(w,v)+\int_{\Sigma_h}v\wedge w\right|
  \le 2D+2\|b\|_\infty .
\]
The antisymmetrization of a \(2\)-cocycle on an abelian group is
biadditive. Replacing \(v\) by \(nv\), dividing by \(n\) and letting
\(n\to\infty\) gives equality of the two alternating pairings with
opposite signs. The universal coefficient theorem and
\(H_2(\mathcal H^\delta;\Z)=\Lambda^2_{\Z}\mathcal H\) identify
\([L]=-\Omega_{H^1}\), using the convention in Theorem~\ref{thm:B}(2).

Finally, \(i^*\beta=\delta\mu_P-L(0,0)\), and a constant \(2\)-cochain
is a bounded coboundary. The restriction in bounded cohomology is
isometric since the quotient is amenable \cite[Remark~2.2]{KKMMM25a}.
Indeed, in the homogeneous resolution on \(\mathcal G^{\bullet+1}\)
one averages a \(\mathcal K\)-invariant cochain over the left translates
indexed by \(\mathcal G/\mathcal K\) with an invariant mean. This gives
a norm-nonincreasing cochain left inverse to restriction
\cite{Mon01,MP03}. Hence \(\|[\beta]\|\le\|\delta\mu_P\|_\infty=D\).
Take \(u_0=[\beta]\).
\end{proof}
\begin{proposition}[Linear genus bound for the average transverse Euler number]\label{prop:mw}
For every \(h\ge 2\), define the intrinsic bounded-cohomology constant
\[
  \mathsf{K}(h) \;:=\; \inf\Bigl\{\,\|u\| \;\Big|\;
    u\in H^2_b(\mathcal{G}^\delta;\R),\; c_{\mathcal{G}}(u)=\Flux^*(\Omega_{H^1})\,\Bigr\}.
\]
Then \(0<\mathsf{K}(h)\le D(\mu_P)<\infty\), and \(\mathsf{K}(h)\)
depends only on \(h\) (independent of the unit-area form \(\omega\) and of the
normalization of \(\mu_P\)). For every \(g\ge 1\) and every homomorphism
\(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\),
\begin{equation}\label{eq:mw-c}
  \bigl|c(\rho)\bigr| \;\le\; 4\,\mathsf{K}(h)\,(g-1),
\end{equation}
and consequently the flat surface bundle \(E_\rho\to\Sigma_g\) satisfies
\begin{equation}\label{eq:mw-euler}
  \Bigl|\bigl\langle e(T_v E_\rho),[C_\mu]\bigr\rangle\Bigr|
  \;\le\; 4(2h-2)\,\mathsf{K}(h)\,(g-1).
\end{equation}
In particular:
\begin{enumerate}
\item For \(g=1\) (base \(T^2\)), \eqref{eq:mw-c}--\eqref{eq:mw-euler} recover
the vanishing \(c(\rho)=0\) and \(\langle e(T_v E_\rho),[C_\mu]\rangle=0\) for
all commuting pairs in \(\Symp_0(\Sigma_h,\omega)\)
\cite[Theorem~1.1]{KKMM23} (via Py's quasimorphism properties in
\cite[Theorem~2.10]{KKMM23}).
\item For every fixed base genus \(g\ge 2\), the set of realizable values
\(\{\langle e(T_v E_\rho),[C_\mu]\rangle : \rho\in\mathrm{Hom}(\pi_1(\Sigma_g),\Symp_0(\Sigma_h,\omega))\}\)
is bounded; in particular, no single fixed base genus \(g\) can realize all
\(\lambda\in\R\setminus\{0\}\) in Theorem~\ref{thm:A}.
\end{enumerate}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:py-ident} gives \(\mathsf{K}(h)\le D(\mu_P)\).
Independence of the unit-area form follows by Moser conjugation.
Let \(g\ge 1\) and \(\rho\colon\pi_1(\Sigma_g)\to\mathcal{G}\) be any
homomorphism. Because \(\Sigma_g\) is aspherical for \(g\ge 1\), \(\rho\)
induces a map \(B\rho\colon\Sigma_g\to B\mathcal{G}^\delta\). For any
\(u\in H^2_b(\mathcal{G}^\delta;\R)\) with
\(c_{\mathcal{G}}(u)=\Flux^*(\Omega_{H^1})\), Gromov's norm inequality and the
exact simplicial volume \(\|\Sigma_g\|=4(g-1)\) for all \(g\ge 1\)
\cite{Gro82} give
\[
  \bigl|c(\rho)\bigr|
  \;=\; \bigl|\langle c_{\mathcal{G}}(u),\,\rho_*[\Sigma_g]\rangle\bigr|
  \;\le\; \|u\|\,\|\rho_*[\Sigma_g]\|_1
  \;\le\; \|u\|\,\|\Sigma_g\|
  \;=\; 4\,\|u\|\,(g-1).
\]
Taking the infimum over all such \(u\) yields~\eqref{eq:mw-c}, and multiplying
by \(|2-2h|=2h-2\) via~\eqref{eq:flux-cup} yields~\eqref{eq:mw-euler}.
Theorem~\ref{thm:A} supplies a representation with \(c(\rho)\ne 0\),
so \(\mathsf K(h)>0\). The two assertions follow from the bounds.
\end{proof}

\begin{corollary}[Linear asymptotic growth of the minimal base genus]\label{cor:gmin}
Fix a fiber genus \(h\ge 2\), and let \(\mathsf{K}(h)>0\) be the constant of
Proposition~\ref{prop:mw}. There exist constants \(N_1(h)\in\Z_{\ge 2}\) and
\(r_P(h)>0\) such that for every \(\lambda\in\R\setminus\{0\}\),
\begin{equation}\label{eq:gmin-asymp}
  \max\Bigl(2,\; 1+\frac{|\lambda|}{4\,\mathsf{K}(h)}\Bigr)
  \;\le\; g_{\min}(h,\lambda)
  \;\le\; 2\,N_1(h)\,\left(\left\lfloor\frac{|\lambda|}{r_P(h)}\right\rfloor+1\right).
\end{equation}
In particular, both \(g_{\min}(h,\lambda)\) and
\(g_{\min}^{\mathrm{ue}}(h,\lambda)\) are \(\Theta_h(|\lambda|)\)
as \(|\lambda|\to\infty\).
\end{corollary}

\begin{proof}
The lower bound in~\eqref{eq:gmin-asymp} follows directly from
Proposition~\ref{prop:mw} (and Proposition~\ref{prop:mw}(1) for
\(g_{\min}\ge 2\)).

For the upper bound, set
\(R_g:=\{c(\rho):\rho\in\mathrm{Hom}(\pi_1(\Sigma_g),\mathcal{G})\}\subset\R\)
for each \(g\ge 1\). Three structural properties hold:
\begin{enumerate}
\item \emph{Symmetry (\(R_g=-R_g\)):} given
\(\rho\colon\pi_1(\Sigma_g)\to\mathcal{G}\) with \(\rho(a_k)=s_k\) and
\(\rho(b_k)=t_k\), define \(\rho'\) by setting
\(\rho'(a_k):=t_{g+1-k}\) and \(\rho'(b_k):=s_{g+1-k}\) for \(1\le k\le g\)
(reversing both the handle order and each pair). Then
\[
  \prod_{k=1}^g \bigl[\rho'(a_k),\rho'(b_k)\bigr]
  \;=\; \prod_{k=1}^g [s_{g+1-k},t_{g+1-k}]^{-1}
  \;=\; \left(\prod_{j=1}^g [s_j,t_j]\right)^{-1}
  \;=\; \id,
\]
so \(\rho'\in\mathrm{Hom}(\pi_1(\Sigma_g),\mathcal{G})\) and
\(c(\rho')=-c(\rho)\).
\item \emph{Subadditivity (\(R_{g}+R_{g'}\subset R_{g+g'}\)):}
concatenating the generating tuples of
\(\rho_1\in\mathrm{Hom}(\pi_1(\Sigma_g),\mathcal{G})\) and
\(\rho_2\in\mathrm{Hom}(\pi_1(\Sigma_{g'}),\mathcal{G})\) yields
\(\rho_1\#\rho_2\in\mathrm{Hom}(\pi_1(\Sigma_{g+g'}),\mathcal{G})\) with
\(c(\rho_1\#\rho_2)=c(\rho_1)+c(\rho_2)\).
\item \emph{Analyticity of \(R_g\):} embedding \(\Sigma_h\) smoothly as a
closed submanifold of \(\R^d\) realizes \(C^\infty(\Sigma_h,\Sigma_h)\) as a
closed subspace of the separable Fr\'echet space \(C^\infty(\Sigma_h,\R^d)\),
hence a Polish space in the \(C^\infty\) topology. The diffeomorphism group
\(\Diff(\Sigma_h)\) is open in \(C^\infty(\Sigma_h,\Sigma_h)\), and its
identity component \(\Diff_0(\Sigma_h)\) is open and closed in
\(\Diff(\Sigma_h)\) (which is locally path-connected), hence Polish. Because
\(\Symp(\Sigma_h,\omega)\cap\Diff_0(\Sigma_h)\) is contractible for \(h\ge 2\)
(Section~\ref{sec:flux-cup}), it coincides with
\(\mathcal{G}=\Symp_0(\Sigma_h,\omega)\); thus
\(\mathcal{G}=\{\varphi\in\Diff_0(\Sigma_h):\varphi^*\omega=\omega\}\) is a
closed subspace of \(\Diff_0(\Sigma_h)\), hence Polish. Consequently,
\[
  \mathrm{Hom}\bigl(\pi_1(\Sigma_g),\mathcal{G}\bigr)
  \;=\; \Bigl\{(s_1,t_1,\dots,s_g,t_g)\in\mathcal{G}^{2g} \;\Big|\;
        \prod_{k=1}^g [s_k,t_k]=\id\Bigr\}
\]
is a closed subspace of the Polish space \(\mathcal{G}^{2g}\), hence Polish.
Because \(\Flux\colon\mathcal{G}\to\mathcal{H}\) is a group homomorphism,
continuity in the \(C^\infty\) topology reduces to continuity at \(\id\); in a
Weinstein neighborhood of the diagonal in \(\Sigma_h\times\Sigma_h\), each
\(\varphi\in\mathcal{G}\) near \(\id\) is represented continuously by a closed
\(1\)-form \(\sigma_\varphi\), and since \(\pi_1(\mathcal{G})=0\) (\(h\ge 2\))
the group flux equals the path flux along \(t\mapsto t\sigma_\varphi\), namely
\(\pm[\sigma_\varphi]\), which depends continuously on \(\varphi\). Hence
\(c\colon\mathrm{Hom}(\pi_1(\Sigma_g),\mathcal{G})\to\R\) is continuous.
Therefore each \(R_g\) is an analytic subset of \(\R\), and hence has the
Baire property \cite[Theorem~29.5]{Kec95}.
\end{enumerate}

By Theorem~\ref{thm:A}, \(\R=\bigcup_{g=1}^\infty R_g\) (with \(0\in R_1\)
realized by the trivial representation). By the Baire category theorem, there
exists \(N_1=N_1(h)\ge 1\) such that \(R_{N_1}\) is non-meager in \(\R\);
moreover \(N_1\ge 2\), because \(R_1=\{0\}\) by Proposition~\ref{prop:mw}(1) is
a singleton and hence meager. By Pettis's theorem \cite[Theorem~9.9]{Kec95},
the difference set \(R_{N_1}-R_{N_1}\) contains an open interval
\((-r_P,r_P)\) for some \(r_P=r_P(h)>0\). Using properties~(1) and~(2),
\[
  (-r_P,r_P)
  \;\subset\; R_{N_1}-R_{N_1}
  \;=\; R_{N_1}+R_{N_1}
  \;\subset\; R_{2N_1}.
\]
Now let \(\lambda\in\R\setminus\{0\}\) be arbitrary, and set
\(J:=\lfloor|\lambda|/r_P\rfloor+1\ge 1\). Then \(0<|\lambda/J|<r_P\), so
\(\lambda/J\in R_{2N_1}\). Iterating concatenation \(J\) times gives
\(\lambda=J\cdot(\lambda/J)\in R_{2J N_1}\), proving
\(g_{\min}(h,\lambda)\le 2 N_1 J\), which is the upper bound
in~\eqref{eq:gmin-asymp}.
\end{proof}

\begin{remark}[Alternative route via smooth local perfectness]
Edtmair's local perfectness theorem \cite[Theorem~1.1]{Edt25} gives
another upper bound. In Step~1 choose \(X_1=\lambda V_1\) and
\(X_2=W_1\) with \(V_1,W_1\) fixed. The inverse commutator of their
time-one maps tends to the identity in \(C^\infty\) as \(\lambda\to 0\).
Thus for some \(\varepsilon_E>0\) it is a product of at most
\(m_{\mathrm{loc}}\) Hamiltonian commutators for
\(|\lambda|\le\varepsilon_E\). Concatenating the resulting tuples gives
\(g_{\min}(h,\lambda)\le
(1+m_{\mathrm{loc}})\lceil|\lambda|/\varepsilon_E\rceil\).
\end{remark}

\section{Diagonal intersections and vanishing for homology sphere bundles}\label{sec:diagonal}

We now prove Theorem~\ref{thm:C} and Corollary~\ref{cor:D}, explaining both why
the disjoint-pairs method succeeds for rational homology \(2m\)-spheres and why
it fails on higher-genus surfaces.

\subsection{The diagonal intersection lemma}\label{subsec:diag-lemma}
\begin{proof}[Proof of Theorem~\ref{thm:C}(1)]
Let \(E_\rho=\widetilde{B}\times_\Gamma F\xrightarrow{\pi} B\) be a \(C^2\)
flat oriented \(F\)-bundle over a closed oriented smooth \(p\)-manifold \(B\)
(\(q=2m=\dim F\le p\)), let \(W=E_\rho\times_B E_\rho\) with projections
\(\pr_1,\pr_2\colon W\to E_\rho\) and diagonal \(\delta\colon E_\rho\hookrightarrow W\),
\(\Delta=\delta(E_\rho)\).

The map \(v\mapsto[(0,v)]\) from \(T_xF\) to the normal space of
\(\Delta_F\subset F\times F\) preserves orientation. Indeed, the
concatenation of the diagonal basis with the second-factor basis has
matrix \(\bigl(\begin{smallmatrix}I&0\\ I&I\end{smallmatrix}\bigr)\).
Thus \(N_{\Delta/W}\cong T_v E_\rho=Q\) as oriented vector bundles, so
\(\delta^*\PD_W([\Delta])=e(Q)\in H^q(E_\rho;\R)\). Using
\(\delta_*[C_\mu]=[C_{\delta_*\mu}]\) and the cap-product convention~\eqref{eq:cap-conv},
for every \(\alpha\in H^{p-q}(W;\R)\),
\begin{align*}
  \bigl\langle\alpha,\PD_W([\Delta])\cap[C_{\delta_*\mu}]\bigr\rangle
  &=\bigl\langle\delta^*\alpha\smile\delta^*\PD_W([\Delta]),[C_\mu]\bigr\rangle\\
  &=\bigl\langle\delta^*\alpha\smile e(Q),[C_\mu]\bigr\rangle\\
  &=\bigl\langle\alpha,\delta_*(e(Q)\cap[C_\mu])\bigr\rangle .
\end{align*}
Hence \(\delta_*(e(Q)\cap[C_\mu])=\PD_W([\Delta])\cap[C_{\delta_*\mu}]\), and
\(\pr_{1*}\circ\delta_*=\id\) implies that \(\delta_*\) is injective.

We next prove~\eqref{eq:diag-vanish}. The key estimate is a bound
on the restrictions of shrinking Thom forms to horizontal plaques,
uniform in the scale.

\paragraph{Normal coordinates.}
Choose a finite good cover of \(B\) by relatively compact coordinate
balls \(U_j\) with flat trivializations extending across their closures,
and a subordinate partition of unity \(\chi_j\). Write
\((b,x,y)\in U_j\times F\times F\) for local coordinates on \(W\).
Fix a smooth Riemannian metric on \(F\). Near the diagonal, the
displacement \(u=\exp_x^{-1}(y)\) in the \(j\)-th chart defines a local
section of \(\pr_1^*Q\). In the same chart the displacement from chart
\(\ell\) is
\[
  v_{\ell j}(x,u)
   =(dT_{\ell j})_x^{-1}
   \exp_{T_{\ell j}(x)}^{-1}\bigl(T_{\ell j}(\exp_x u)\bigr),
\]
where \(T_{\ell j}\) is the locally constant \(C^2\) transition map.
The weighted sum \(v=\sum_\ell\chi_\ell v_{\ell j}\) is a global
\(C^1\) section near \(\Delta\). Each \(v_{\ell j}\) has value zero and
\(u\)-derivative the identity at \(u=0\). Taylor's theorem, compactness
and the finite set of transitions give uniformly
\[
  v_{\ell j}=u+O(|u|^2),\qquad D_u v=I+O(|u|),\qquad
  d_b v=\sum_\ell d\chi_\ell\,(v_{\ell j}-u)=O(|u|^2).
\]
Here \(d_b\) is taken with \(x,y\) fixed. In particular
\(\tfrac12|u|\le |v|\le 2|u|\) for small \(|u|\).

Use compatible smooth structures on \(E_\rho\) and \(W\) and a
\(C^1\) oriented bundle isomorphism \(\Upsilon\colon Q\to Q_{\rm sm}\)
to a smooth bundle over \(E_\rho\) \cite[Chs.~2 and~4]{Hir76}.
Equip \(Q_{\rm sm}\) with a smooth metric and take a smooth closed
Thom form \(\tau\) supported in the unit disk bundle \cite[\S6]{BT82}.
The map \(\Phi=(\pr_1,\Upsilon v)\) into \(Q_{\rm sm}\) identifies a
neighborhood of \(\Delta\) with a neighborhood of the zero section.
In fact its derivative is invertible there, and it induces the oriented
normal isomorphism above. The inverse function theorem and compactness
of \(\Delta\) give a single such neighborhood: otherwise two distinct
points with the same image could approach a common point of the diagonal,
contradicting local injectivity. Choose \(\varepsilon_0>0\) so that the
closed disk bundle of radius \(2\varepsilon_0\) lies in the image. Let
\(\mathcal N\) be its inverse image and write
\[
  \Phi_\varepsilon=(\pr_1,\Upsilon v/\varepsilon),\qquad
  \tau_\varepsilon=\Phi_\varepsilon^*\tau,\qquad
  0<\varepsilon\le\varepsilon_0 .
\]
Extend the continuous forms \(\tau_\varepsilon\) by zero outside
\(\mathcal N\). They vanish near its boundary.

\paragraph{Smooth representatives.}
For each fixed \(\varepsilon\), approximate the \(C^1\) map
\(\Phi_\varepsilon\) on a neighborhood of \(\mathcal N\) by a smooth
map \(G_\varepsilon\) into the total space of \(Q_{\rm sm}\), in the
\(C^1\) topology. This uses ordinary smooth approximation of maps
\cite[Ch.~2]{Hir76}. We need no smoothness of \(\pr_1\) in the chosen
smooth structures. Take the approximation close enough that a short
geodesic homotopy between the two maps stays outside the unit disk
bundle on \(\partial\mathcal N\), where
\(|\Phi_\varepsilon|=2\varepsilon_0/\varepsilon\ge 2\), and that
\[
  \|\widehat{\tau}_\varepsilon-\tau_\varepsilon\|_{C^0(W)}<\varepsilon,
  \qquad \widehat{\tau}_\varepsilon=G_\varepsilon^*\tau
\]
with the latter form extended by zero. The smooth closed form
\(\widehat{\tau}_\varepsilon\) represents \(\PD_W([\Delta])\). Indeed,
as maps of pairs to the bundle and the complement of the unit disk,
\(G_\varepsilon\) and \(\Phi_\varepsilon\) are homotopic, and rescaling
gives a homotopy to \(\Phi_{\varepsilon_0}\). This last map is an
oriented tubular identification. The pullback of the relative Thom
class therefore maps to the stated Poincar\'e dual by excision.

\paragraph{Plaque estimate.}
On the support of \(\tau_\varepsilon\) we have
\(|u|\le C\varepsilon\). In local smooth coordinates on \(Q_{\rm sm}\),
the fiber coordinate \(w_\varepsilon=\Upsilon(b,x)v/\varepsilon\)
satisfies
\[
  d_b w_\varepsilon
  =(d_b\Upsilon)v/\varepsilon+\Upsilon d_b v/\varepsilon
  =O(1)+O(\varepsilon).
\]
The base coordinate of \(\Phi_\varepsilon\) also has bounded derivative
along plaques. Compactness of the unit disk bundle and boundedness of
the coefficients of \(\tau\) now give
\begin{equation}\label{eq:unif-bound}
  \|\tau_\varepsilon|_{U_j\times\{(x,y)\}}\|_{C^0}\le M
\end{equation}
with \(M\) independent of \(j,x,y,\varepsilon\). For fixed \(x\ne y\)
this restriction is zero for all sufficiently small \(\varepsilon\).

For a smooth closed \((p-q)\)-form \(\alpha\), the order-zero estimate
\eqref{eq:rs-order0} allows us to replace
\(\widehat{\tau}_\varepsilon\) by \(\tau_\varepsilon\) with error
\(O(\varepsilon)\). Since \(\nu(\Delta_F)=0\), dominated convergence
in the plaque integrals \eqref{eq:rs-def} gives
\[
  \langle[\alpha]\smile\PD_W([\Delta]),[C_\nu]\rangle
  =\lim_{\varepsilon\to 0} C_\nu(\alpha\wedge\tau_\varepsilon)=0.
\]
This proves~\eqref{eq:diag-vanish}. In the examples with \(p=q=2\),
equality of \([C_\nu]\) and \([C_{\delta_*\mu}]\) would force
\(\delta_*(e(Q)\cap[C_\mu])=0\), contrary to injectivity and
Theorem~\ref{thm:A}.
\end{proof}

\subsection{Rational homology spheres and Pontryagin numbers}

\begin{proof}[Proof of Theorem~\ref{thm:C}(2) and Corollary~\ref{cor:D}(1)]
Let \(F\) be a closed connected oriented smooth \(2m\)-manifold with
\(H^*(F;\R)\cong H^*(S^{2m};\R)\) (so \(\chi(F)=2\)), let \(p\ge 2m\), and set
\[
  x \;:=\; \tfrac{1}{2}\,e(T_v E_\rho) \;\in\; H^{2m}(E_\rho;\R).
\]
Since \(\chi(F)=2\), the restriction of \(x\) to each fiber \(F\) is the
oriented cohomology generator \([F]^\vee\in H^{2m}(F;\R)\).

\paragraph{Step 1: Diagonal class on \(W_2=E_\rho\times_B E_\rho\).}
By the Leray--Hirsch theorem applied to \(\pi\colon E_\rho\to B\),
\[
  H^*(E_\rho;\R) \;=\; \pi^* H^*(B;\R)\,\oplus\,\pi^* H^*(B;\R)\cdot x,
\]
and in particular \(\pi^*\colon H^*(B;\R)\to H^*(E_\rho;\R)\) is injective.
Applying Leray--Hirsch again to the pullback \(F\)-bundle
\(\pr_1\colon W_2\to E_\rho\) using the class \(\pr_2^* x\) (which restricts to
\([F]^\vee\) on each fiber of \(\pr_1\)) gives
\[
  H^*(W_2;\R) \;=\; \pr_1^* H^*(E_\rho;\R)\,\oplus\,\pr_1^* H^*(E_\rho;\R)\cdot \pr_2^* x.
\]
In degree \(2m\), combining the two decompositions yields
\[
  H^{2m}(W_2;\R) \;=\; \Pi_2^* H^{2m}(B;\R)\,\oplus\,\R\cdot \pr_1^* x\,\oplus\,\R\cdot \pr_2^* x,
\]
where \(\Pi_2=\pi\circ\pr_1\colon W_2\to B\). Hence
\(\PD_{W_2}([\Delta])=\Pi_2^*\zeta + a_1 \pr_1^* x + a_2 \pr_2^* x\) for unique
\(\zeta\in H^{2m}(B;\R)\) and \(a_1,a_2\in\R\). Restricting to a single fiber
\(F\times F\), where
\(\PD_{F\times F}([\Delta_F])=[F]^\vee\times 1 + 1\times[F]^\vee\) (since
\(H^k(F;\R)=0\) for \(0<k<2m\)), gives \(a_1=a_2=1\). Pulling back along the
diagonal \(\delta\colon E_\rho\hookrightarrow W_2\) yields
\[
  e(T_v E_\rho) \;=\; \delta^*\PD_{W_2}([\Delta]) \;=\; \pi^*\zeta + 2x \;=\; \pi^*\zeta + e(T_v E_\rho),
\]
so \(\pi^*\zeta=0\). By injectivity of \(\pi^*\), \(\zeta=0\), and therefore
\begin{equation}\label{eq:s2m-diag}
  \PD_{W_2}([\Delta]) \;=\; \pr_1^* x + \pr_2^* x \;\in\; H^{2m}(W_2;\R).
\end{equation}

\paragraph{Step 2: Threefold fiber product cancellation.}
Consider the threefold fiber product
\(W_3=E_\rho\times_B E_\rho\times_B E_\rho=\widetilde{B}\times_\Gamma F^3\)
with coordinate projections \(q_1,q_2,q_3\colon W_3\to E_\rho\) and pairwise
projections \(q_{ij}=(q_i,q_j)\colon W_3\to W_2\) (\(1\le i<j\le 3\)), equipped
with the \(\Gamma\)-invariant product probability measure \(\mu^{\times 3}\)
and a Whitney-smoothed \(C^\infty\) manifold structure. Set
\(x_i:=q_i^* x\in H^{2m}(W_3;\R)\).

Let \(\beta\) be a smooth closed \((p-2m)\)-form on \(E_\rho\).
For \(i<j\), the \(C^2\) projection \(q_{ij}\) pulls
\(\widehat{\tau}_\varepsilon\) back to a closed \(C^1\) representative
of \(x_i+x_j\) by~\eqref{eq:s2m-diag}. The error in replacing it by
\(q_{ij}^*\tau_\varepsilon\) is \(O(\varepsilon)\) in the \(C^0\) norm.
The projection identifies each horizontal plaque with the corresponding
plaque in \(W_2\), so the bound~\eqref{eq:unif-bound} still holds.
By Fubini, the set \(z_i=z_j\) has \(\mu^{\times 3}\)-measure zero.
Pairing with \(q_1^*\beta\) and using dominated convergence gives
\begin{align}
  \bigl\langle q_1^*\beta\smile(x_1+x_2),\,[C_{\mu^{\times 3}}]\bigr\rangle &= 0,\label{eq:w3-1}\\
  \bigl\langle q_1^*\beta\smile(x_2+x_3),\,[C_{\mu^{\times 3}}]\bigr\rangle &= 0,\label{eq:w3-2}\\
  \bigl\langle q_1^*\beta\smile(x_1+x_3),\,[C_{\mu^{\times 3}}]\bigr\rangle &= 0.\label{eq:w3-3}
\end{align}
Adding the first and third equations and subtracting the second
isolates \(2x_1=q_1^* e(T_v E_\rho)\), so
\begin{align*}
  0&=\bigl\langle q_1^*(\beta\smile e(T_v E_\rho)),[C_{\mu^{\times 3}}]\bigr\rangle\\
   &=\bigl\langle\beta\smile e(T_v E_\rho),(q_1)_*[C_{\mu^{\times 3}}]\bigr\rangle\\
   &=\bigl\langle\beta\smile e(T_v E_\rho),[C_\mu]\bigr\rangle .
\end{align*}
Since \(\beta\in H^{p-2m}(E_\rho;\R)\) was arbitrary,
\(e(T_v E_\rho)\cap[C_\mu]=0\in H_{p-2m}(E_\rho;\R)\), proving
Theorem~\ref{thm:C}(2).

\paragraph{Step 3: Proof of Corollary~\ref{cor:D}(1).}
Suppose \(p=4m\) and \(f\colon E_\rho\xrightarrow{\;\sim\;} S(\xi)\) is a
fiber-preserving, orientation-preserving homeomorphism onto the unit sphere
bundle of an oriented rank-\((2m+1)\) real vector bundle \(\xi\to B^{4m}\).
(When \(m=1\), Kneser's theorem \(\Homeo_+(S^2)\simeq\SO(3)\) \cite{Kne26}
guarantees that every oriented topological \(S^2\)-bundle---and hence every
\(C^2\) flat oriented \(S^2\)-bundle---has this form; in the \(C^\infty\)
category this also follows from Smale's theorem \cite{Sma59}.) Because \(f\)
covers \(\id_B\) and preserves fiber orientation, the induced homeomorphism
\(f\times_B f\colon W_2(E_\rho)\xrightarrow{\;\sim\;} W_2(S(\xi))\) preserves
orientation on both base and fibers, hence preserves the fundamental class of
\(W_2\) and maps \([\Delta_{E_\rho}]\) to \([\Delta_{S(\xi)}]\). By naturality
of Poincar\'e duality under orientation-preserving homeomorphisms of closed
topological manifolds,
\((f\times_B f)^*\PD_{W_2(S(\xi))}([\Delta_{S(\xi)}])=\PD_{W_2(E_\rho)}([\Delta_{E_\rho}])\).
Applying \(\delta_{E_\rho}^*\) and using the diagonal Euler-class formula of
Subsection~\ref{subsec:diag-lemma} Part~1 on both \(E_\rho\) and \(S(\xi)\)
yields
\[
  e(T_v E_\rho)
  \;=\; \delta_{E_\rho}^*\PD_{W_2(E_\rho)}([\Delta_{E_\rho}])
  \;=\; f^*\bigl(\delta_{S(\xi)}^*\PD_{W_2(S(\xi))}([\Delta_{S(\xi)}])\bigr)
  \;=\; f^* e\bigl(T_v S(\xi)\bigr).
\]
For the smooth sphere bundle \(S(\xi)\xrightarrow{\pi_\xi} B^{4m}\) we have
\(T_v S(\xi)\oplus\underline{\R}\cong\pi_\xi^*\xi\), hence
\(e(T_v S(\xi))^2 = p_m(T_v S(\xi)) = \pi_\xi^* p_m(\xi)\). Pulling back by
\(f^*\) (using \(\pi_\xi\circ f=\pi\)) gives
\(e(T_v E_\rho)^2 = \pi^* p_m(\xi)\) in \(H^{4m}(E_\rho;\R)\). Taking
\(\beta=e(T_v E_\rho)\) in~\eqref{eq:sphere-vanish} and using
\(\pi_*[C_\mu]=[B^{4m}]\) yields
\[
  \bigl\langle p_m(\xi),[B^{4m}]\bigr\rangle
  \;=\; \bigl\langle\pi^* p_m(\xi),[C_\mu]\bigr\rangle
  \;=\; \bigl\langle e(T_v E_\rho)^2,[C_\mu]\bigr\rangle
  \;=\; 0.
\]
\end{proof}

\subsection{The diagonal and product cycles for surface fibers}
\begin{proof}[Proof of Corollary~\ref{cor:D}(2)]
Let \(E_\rho\to\Sigma_g\) be a flat oriented \(\Sigma_h\)-bundle (\(h\ge 1\))
with holonomy in \(\Symp_0(\Sigma_h,\omega)\) admitting a smooth fiber-bundle
trivialization \(\bar{\Phi}\colon\Sigma_g\times\Sigma_h\xrightarrow{\;\sim\;} E_\rho\)
(which exists automatically for \(h\ge 2\) by Lemma~\ref{lem:triv}, and is
assumed for \(h=1\)), equipped with the transverse area measure \(\mu=\omega\)
and fiber square \(W\cong\Sigma_g\times\Sigma_h^{(1)}\times\Sigma_h^{(2)}\).
Write the K\"unneth decomposition of \(\Omega:=[\bar{\Phi}^*\omega_{\mathrm{trans}}]\in H^2(\Sigma_g\times\Sigma_h;\R)\)
directly as
\[
  \Omega \;=\; c\,([\Sigma_g]^\vee\times 1)
              + \sum_{k=1}^g\bigl(\alpha_k\times\theta_k+\beta_k\times\psi_k\bigr)
              + (1\times[\omega]),
\]
where \(\theta_k,\psi_k\in H^1(\Sigma_h;\R)\) are the \((1,1)\)-K\"unneth
components of \(\Omega\) (which for \(h\ge 2\) coincide with
\(\Flux(\rho(a_k)),\Flux(\rho(b_k))\) by Section~\ref{sec:flux-cup}).
Regardless of whether \(h=1\) or \(h\ge 2\), the pointwise vanishing
\(\omega_{\mathrm{trans}}\wedge\omega_{\mathrm{trans}}\equiv 0\) gives
\(\int_{\Sigma_g\times\Sigma_h}\Omega\smile\Omega=0\), which by the exact
Koszul-sign expansion of Section~\ref{sec:flux-cup} Step~3 forces
\(c=\sum_{k=1}^g\int_{\Sigma_h}\theta_k\wedge\psi_k\).

Denote by \(\Omega_1,\Omega_2\in H^2(W;\R)\) the pullbacks of \(\Omega\) to the
two fiber factors; by Proposition~\ref{prop:rs-smooth},
\([C_{\mu\times\mu}]=\PD_W(\Omega_1\smile\Omega_2)\in H_2(W;\R)\). Since
\([C_{\delta_*\mu}]\) and \([C_{\mu\times\mu}]\) share the same pushforwards
under \(\Pi\), \(\pr_1\), and \(\pr_2\), they agree on every K\"unneth summand of
\(H^2(W;\R)\) except possibly the cross-summand
\(1\otimes H^1(\Sigma_h^{(1)};\R)\otimes H^1(\Sigma_h^{(2)};\R)\). For any
\(u,v\in H^1(\Sigma_h;\R)\), denote by \(u^{(1)}\wedge v^{(2)}\) the
corresponding class in \(H^2(W;\R)\). Evaluating on \([C_{\delta_*\mu}]\) gives
\[
  B_\Delta(u,v) \;:=\; \bigl\langle u^{(1)}\wedge v^{(2)},\,[C_{\delta_*\mu}]\bigr\rangle
  \;=\; \bigl\langle u\wedge v,\,[C_\mu]\bigr\rangle
  \;=\; c\int_{\Sigma_h} u\wedge v.
\]
Evaluating on \([C_{\mu\times\mu}]\) requires pairing \(u^{(1)}\wedge v^{(2)}\)
with the \((1,1,0)\) component of \(\Omega_1\) and the \((1,0,1)\) component of
\(\Omega_2\). Keeping track of the degree-\(1\) Koszul permutation sign,
\[
  u^{(1)}\wedge v^{(2)}\wedge(\alpha_k\wedge\theta_k^{(1)})\wedge(\beta_k\wedge\psi_k^{(2)})
  \;=\; +\,(\alpha_k\wedge\beta_k)\wedge(u^{(1)}\wedge\theta_k^{(1)})\wedge(v^{(2)}\wedge\psi_k^{(2)}),
\]
and the swapped term \((\beta_k\wedge\psi_k^{(1)})\wedge(\alpha_k\wedge\theta_k^{(2)})\)
carries the opposite sign, yielding the exact skew-symmetric bilinear form
\begin{equation}\label{eq:Bx}
  \begin{aligned}
  B_\times(u,v)&:=\bigl\langle u^{(1)}\wedge v^{(2)},[C_{\mu\times\mu}]\bigr\rangle\\
  &=\sum_{k=1}^g\left[
        \left(\int_{\Sigma_h} u\wedge\theta_k\right)\left(\int_{\Sigma_h} v\wedge\psi_k\right)
       -\left(\int_{\Sigma_h} u\wedge\psi_k\right)\left(\int_{\Sigma_h} v\wedge\theta_k\right)
        \right].
  \end{aligned}
\end{equation}

\begin{itemize}
\item \emph{Case \(h=1\) (\(F=T^2\)):} Because \(\dim H^1(T^2;\R)=2\), the space
\(\Lambda^2 H^1(T^2;\R)^*\) is \(1\)-dimensional. Writing \(\theta_k=a_k' dx+b_k' dy\)
and \(\psi_k=r_k dx+s_k dy\) on the standard basis \(\{dx,dy\}\), direct
substitution in~\eqref{eq:Bx} gives
\[
  B_\times(dx,dy) \;=\; \sum_{k=1}^g\bigl(b_k'(-r_k)-s_k(-a_k')\bigr)
  \;=\; \sum_{k=1}^g(a_k' s_k - b_k' r_k) \;=\; B_\Delta(dx,dy).
\]
Hence \(B_\times\equiv B_\Delta\), and therefore
\([C_{\mu\times\mu}]=[C_{\delta_*\mu}]\) in \(H_2(W;\R)\) identically.
In fact, for any flat \(\Diff_0(T^2)\)-bundle, the inclusion of the
translations into \(\Diff_0(T^2)\) is a homotopy equivalence
\cite{EE69,Gra73}. The structure group thus reduces to translations,
so \(T_v E_\rho\) is trivial and \(e(T_v E_\rho)=0\).
\item \emph{Case \(h\ge 2\) (\(F=\Sigma_h\)):} Choose two disjoint
non-separating simple closed curves \(C_1,C_2\subset\Sigma_h\) in distinct
handles, with disjoint symplectic collars
\(A_i\cong(\R/\Z)_{s_i}\times(-a,a)_{r_i}\) and
\(\omega|_{A_i}=ds_i\wedge dr_i\). Such coordinates follow by integrating
the area density in the normal coordinate and shrinking both collars.
Choose \(a>0\) small enough that \(4a<1\). For a smooth
bump \(\kappa_{\mathrm{bump}}\in C_c^\infty((-a,a))\) of integral \(1\),
define the closed \(1\)-forms \(\gamma_i:=[\kappa_{\mathrm{bump}}(r_i)\,dr_i]\in H^1(\Sigma_h;\R)\)
(\(i=1,2\)), and extend \(\{\gamma_1,\gamma_2\}\) to a symplectic basis
\(\{\gamma_i,\delta_i\}_{i=1}^h\) of \(H^1(\Sigma_h;\R)\) satisfying
\(\int_{\Sigma_h}\gamma_i\wedge\delta_j=\delta_{ij}\). For nonzero scalars
\(c_1,c_2\), define symplectic vector fields
\(X_i=c_i\kappa_{\mathrm{bump}}(r_i)\partial_{s_i}\) on \(A_i\) (\(i=1,2\)), so
that \(\iota_{X_i}\omega=c_i\kappa_{\mathrm{bump}}(r_i)\,dr_i\). Since
\(\supp(X_1)\cap\supp(X_2)=\emptyset\), the diffeomorphisms
\(f_1=\exp(X_1)\) and \(f_2=\exp(X_2)\in\Symp_0(\Sigma_h,\omega)\) commute
and define a smoothly trivial suspension over \(B=T^2\) with fluxes
\(\theta_1=c_1\gamma_1\) and \(\psi_1=c_2\gamma_2\). Then
\(c=\int_{\Sigma_h} c_1\gamma_1\wedge c_2\gamma_2=0\), so
\(\langle e(T_v E_\rho),[C_\mu]\rangle=0\) and \(B_\Delta\equiv 0\). Yet for
the class \(\alpha=\delta_1^{(1)}\wedge\delta_2^{(2)}-\delta_2^{(1)}\wedge\delta_1^{(2)}\),
equation~\eqref{eq:Bx} gives
\[
  \bigl\langle\alpha,\,[C_{\delta_*\mu}]\bigr\rangle = 0,
  \qquad
  \bigl\langle\alpha,\,[C_{\mu\times\mu}]\bigr\rangle
  = B_\times(\delta_1,\delta_2)-B_\times(\delta_2,\delta_1)
  = 2 c_1 c_2 \neq 0.
\]
Hence \([C_{\mu\times\mu}]\neq [C_{\delta_*\mu}]\) in \(H_2(W;\R)\).
\end{itemize}
\end{proof}

\begin{remark}[Fiber-square consistency check for Theorem~\ref{thm:A}]
On \(\Sigma_h\times\Sigma_h\), the Poincar\'e dual of the diagonal is
\[
  \PD_{\Sigma_h\times\Sigma_h}([\Delta_{\Sigma_h}])
  \;=\; \omega_1 + \omega_2
       + \sum_{i=1}^h\bigl(\delta_i^{(1)}\wedge\gamma_i^{(2)}-\gamma_i^{(1)}\wedge\delta_i^{(2)}\bigr)
\]
(verified by \(\delta^*\PD=(2-2h)\omega\)). For each handle \(i=1,\dots,h\),
\(B_\Delta(\delta_i,\gamma_i)-B_\Delta(\gamma_i,\delta_i)=-2c\), so summing
over all \(h\) handles and adding \(\omega_1+\omega_2\) gives
\(2c-2hc=(2-2h)c\) on \([C_{\delta_*\mu}]\). By contrast, expanding~\eqref{eq:Bx}
in the symplectic basis \(\{\gamma_i,\delta_i\}\) yields
\(\sum_{i=1}^h\bigl(B_\times(\delta_i,\gamma_i)-B_\times(\gamma_i,\delta_i)\bigr)=-2c\),
so evaluating \(\PD_W([\Delta])\) on \([C_{\mu\times\mu}]\) produces the exact
cancellation \(2c-2c=0\) mandated by Theorem~\ref{thm:C}(1).
\end{remark}

\subsection{Concluding remarks and open questions}

\begin{remark}[Vanishing on non-isolated compact leaves in \(C^1\) suspensions]
Although Problem~F.5.1 concerns non-atomic measures, we record an elementary
companion observation regarding atomic (compact-leaf) components of a \(C^1\)
flat \(F\)-bundle \(\rho\colon\Gamma\to\Diff_+^1(F)\) that complements
Hurder--Mitsumatsu's almost-compact vanishing theorem \cite{HM94}
(Theorem~F.5.2 in \cite{Lan92}): a compact leaf through a non-isolated point
of \(\Fix(\Gamma')\) (for any finite-index subgroup \(\Gamma'\le\Gamma\)) has
\(e(Q)|_{L_{x_0}}=0\), and therefore contributes nothing to
\(e(Q)\cap[C_\mu]\). Indeed, suppose \(\Gamma'\le\Gamma\) is a finite-index
subgroup and \(x_0\in F\) is a non-isolated point of \(\Fix(\Gamma')\) (so
there exist \(x_n\in\Fix(\Gamma')\setminus\{x_0\}\) with \(x_n\to x_0\)). Since \(\Fix(\Gamma')\) is closed, \(x_0\in\Fix(\Gamma')\), so
the leaf \(L_{x_0}\) through \(x_0\) is compact and finitely covered by
\(\widetilde{L}_{x_0}:=\widetilde{B}/\Gamma'\). Passing to a subsequence of
unit tangent vectors \(\exp_{x_0}^{-1}(x_n)/|\exp_{x_0}^{-1}(x_n)|\) yields a
unit vector \(v_0\in S(T_{x_0}F)\) fixed by \(D_{x_0}\rho(\gamma)\) for all
\(\gamma\in\Gamma'\). Thus the pullback of \(Q|_{L_{x_0}}\) to
\(\widetilde{L}_{x_0}\) splits off a trivial line bundle, giving
\(e(Q|_{\widetilde{L}_{x_0}})=0\). Because the finite-cover pullback
\(H^q(L_{x_0};\R)\to H^q(\widetilde{L}_{x_0};\R)\) is injective (via transfer),
\(e(Q)|_{L_{x_0}}=0\in H^q(L_{x_0};\R)\).
\end{remark}

\begin{remark}[Remaining open questions]
The results suggest the following refinements of Question~\ref{q:f51}.
\begin{enumerate}
\item \emph{Amenability.} For a singular atomless transverse measure
\(\mu\), does amenability of the measured leaf relation with respect to
\(\mu\) suffice for \(e(Q)\cap[C_\mu]=0\)? Theorem~1.4 of \cite{HMam}
uses complete amenability, and Corollary~1.2 there applies to the
absolutely continuous case.
\item \emph{Fibers with intermediate rational cohomology.} Theorem~\ref{thm:C}(2)
covers all closed oriented rational homology \(2m\)-spheres (where
\(H^k(F;\R)=0\) for \(0<k<2m\)), while Theorem~\ref{thm:A} refutes vanishing
for surfaces \(\Sigma_h\) (\(h\ge 2\), where \(H^1(\Sigma_h;\R)\neq 0\)) and
their products. For simply connected closed oriented \(2m\)-manifolds with
nonzero intermediate cohomology---for instance \(F=\mathbb{C}P^2\) or
\(F=S^2\times S^2\)---does \(e(T_v E_\rho)\cap[C_\mu]=0\) hold for all \(C^2\)
flat \(F\)-bundles and all atomless invariant probability measures \(\mu\)?
\item \emph{Minimal base genus and explicit factorizations.} While
Subsection~\ref{subsec:genus-bound} determines the linear asymptotic growth
\(g_{\min}(h,\lambda)=\Theta_h(|\lambda|)\) as \(|\lambda|\to\infty\) (with
\(g_{\min}(h,\lambda)\ge 2\) by Theorem~\ref{thm:B}(3) and \cite{KKMM23}, and
ineffective upper-bound constants \(N_1(h),r_P(h)\) from the Baire--Pettis
argument), what is the exact smallest base genus
\(g_*(h):=\min_{\lambda\neq 0}g_{\min}(h,\lambda)\ge 2\) admitting a
homomorphism \(\rho\colon\pi_1(\Sigma_g)\to\Symp_0(\Sigma_h,\omega)\) with
\(\langle e(T_v E_\rho),[C_\mu]\rangle\neq 0\) (in particular, does
\(g_*(h)=2\) occur?), what is the optimal constant \(\mathsf{K}(h)\) in
Proposition~\ref{prop:mw}, and can one give explicit commutator factors
for a representation of genus \(g_*(h)\)?
\end{enumerate}
\end{remark}



\begin{thebibliography}{KKMMM25a}

\bibitem[Ban78]{Ban78}
A.~Banyaga,
\emph{Sur la structure du groupe des diff\'eomorphismes qui pr\'eservent une forme symplectique},
Comment.\ Math.\ Helv.\ \textbf{53} (1978), no.~2, 174--227.
\href{https://doi.org/10.1007/BF02566074}{doi:10.1007/BF02566074}.

\bibitem[Ban97]{Ban97}
A.~Banyaga,
\emph{The Structure of Classical Diffeomorphism Groups},
Mathematics and its Applications, vol.~400, Kluwer Academic Publishers, Dordrecht, 1997.

\bibitem[BT82]{BT82}
R.~Bott and L.~W.~Tu,
\emph{Differential Forms in Algebraic Topology},
Graduate Texts in Mathematics, vol.~82, Springer-Verlag, New York, 1982.

\bibitem[EE69]{EE69}
C.~J.~Earle and J.~Eells,
\emph{A fibre bundle description of Teichm\"uller theory},
J.\ Differential Geom.\ \textbf{3} (1969), 19--43.
\href{https://doi.org/10.4310/jdg/1214428816}{doi:10.4310/jdg/1214428816}.

\bibitem[Edt25]{Edt25}
O.~Edtmair,
\emph{Smooth perfectness of Hamiltonian diffeomorphism groups},
preprint (2025), \href{https://arxiv.org/abs/2509.16327}{arXiv:2509.16327}.

\bibitem[Gra73]{Gra73}
A.~Gramain,
\emph{Le type d'homotopie du groupe des diff\'eomorphismes d'une surface compacte},
Ann.\ Sci.\ \'Ecole Norm.\ Sup.\ (4) \textbf{6} (1973), no.~1, 53--66.
\href{https://doi.org/10.24033/asens.1242}{doi:10.24033/asens.1242}.

\bibitem[Gro82]{Gro82}
M.~Gromov,
\emph{Volume and bounded cohomology},
Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{56} (1982), 5--99.

\bibitem[Hir76]{Hir76}
M.~W.~Hirsch,
\emph{Differential Topology},
Graduate Texts in Mathematics, vol.~33, Springer-Verlag, New York, 1976.

\bibitem[Hur03]{Hur03}
S.~Hurder,
\emph{Foliation geometry/topology problem set},
Geometry and Foliations 2003, Kyoto, revised December 2003, Problem~16.1, p.~24.
\href{https://homepages.math.uic.edu/~hurder/papers/58manuscript.pdf}{Author's manuscript}.

\bibitem[HM91]{HM91}
S.~Hurder and Y.~Mitsumatsu,
\emph{The intersection product of transverse invariant measures},
Indiana Univ.\ Math.\ J.\ \textbf{40} (1991), no.~4, 1169--1183.
\href{https://doi.org/10.1512/iumj.1991.40.40052}{doi:10.1512/iumj.1991.40.40052}.

\bibitem[HM94]{HM94}
S.~Hurder and Y.~Mitsumatsu,
\emph{Transverse Euler classes of foliations on non-atomic foliation cycles},
in \emph{Differential Topology, Foliations, and Group Actions} (Rio de Janeiro, 1992),
Contemp.\ Math., vol.~161, Amer.\ Math.\ Soc., Providence, RI, 1994, pp.~29--39.

\bibitem[HMam]{HMam}
S.~Hurder and Y.~Mitsumatsu,
\emph{The transverse Euler class for amenable foliations},
unpublished manuscript posted at \url{https://homepages.math.uic.edu/~hurder/papers/41manuscript.pdf}.

\bibitem[KKMM23]{KKMM23}
M.~Kawasaki, M.~Kimura, T.~Matsushita, and M.~Mimura,
\emph{Commuting symplectomorphisms on a surface and the flux homomorphism},
Geom.\ Funct.\ Anal.\ \textbf{33} (2023), no.~5, 1322--1353.
\href{https://doi.org/10.1007/s00039-023-00644-9}{doi:10.1007/s00039-023-00644-9}.

\bibitem[KKMMM25a]{KKMMM25a}
M.~Kawasaki, M.~Kimura, S.~Maruyama, T.~Matsushita, and M.~Mimura,
\emph{The space of non-extendable quasimorphisms},
Algebr.\ Geom.\ Topol.\ \textbf{25} (2025), no.~2, 1169--1226.
\href{https://arxiv.org/abs/2107.08571}{arXiv:2107.08571}.

\bibitem[KKMMM25b]{KKMMM25b}
M.~Kawasaki, M.~Kimura, S.~Maruyama, T.~Matsushita, and M.~Mimura,
\emph{Flux homomorphism and bilinear form constructed from Shelukhin's quasimorphism},
preprint (2025), \href{https://arxiv.org/abs/2503.10283}{arXiv:2503.10283}.

\bibitem[Kec95]{Kec95}
A.~S.~Kechris,
\emph{Classical Descriptive Set Theory},
Graduate Texts in Mathematics, vol.~156, Springer-Verlag, New York, 1995.

\bibitem[Kne26]{Kne26}
H.~Kneser,
\emph{Die Deformationss\"atze der einfach zusammenh\"angenden Fl\"achen},
Math.\ Z.\ \textbf{25} (1926), 362--372.
\href{https://doi.org/10.1007/BF01283844}{doi:10.1007/BF01283844}.

\bibitem[KM05]{KM05}
D.~Kotschick and S.~Morita,
\emph{Signatures of foliated surface bundles and the symplectomorphism groups of surfaces},
Topology \textbf{44} (2005), no.~1, 131--149.
\href{https://doi.org/10.1016/j.top.2004.05.002}{doi:10.1016/j.top.2004.05.002}.

\bibitem[KM07]{KM07}
D.~Kotschick and S.~Morita,
\emph{Characteristic classes of foliated surface bundles with area-preserving holonomy},
J.\ Differential Geom.\ \textbf{75} (2007), no.~2, 273--302.
\href{https://doi.org/10.4310/jdg/1175266266}{doi:10.4310/jdg/1175266266}.

\bibitem[Lan92]{Lan92}
R.~Langevin,
\emph{A list of questions about foliations},
in \emph{Differential Topology, Foliations, and Group Actions} (Rio de Janeiro, 1992),
Contemp.\ Math., vol.~161, Amer.\ Math.\ Soc., Providence, RI, 1994, pp.~59--80.

\bibitem[Mar26]{Mar26}
S.~Maruyama,
\emph{Weak boundedness of characteristic classes for foliated sphere bundles},
preprint (2026), \href{https://arxiv.org/abs/2612.03386v2}{arXiv:2612.03386v2}.

\bibitem[MS17]{MS17}
D.~McDuff and D.~Salamon,
\emph{Introduction to Symplectic Topology},
3rd ed., Oxford Graduate Texts in Mathematics, Oxford University Press, Oxford, 2017.

\bibitem[Mit92]{Mit92}
Y.~Mitsumatsu,
\emph{On the self-intersections of foliation cycles},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{334} (1992), no.~2, 851--860.
\href{https://doi.org/10.1090/S0002-9947-1992-1091705-5}{doi:10.1090/S0002-9947-1992-1091705-5}.

\bibitem[Mon01]{Mon01}
N.~Monod,
\emph{Continuous Bounded Cohomology of Locally Compact Groups},
Lecture Notes in Mathematics, vol.~1758, Springer-Verlag, Berlin, 2001.

\bibitem[MP03]{MP03}
N.~Monod and S.~Popa,
\emph{On co-amenability for groups and von Neumann algebras},
C.\ R.\ Math.\ Acad.\ Sci.\ Soc.\ R.\ Can.\ \textbf{25} (2003), no.~3, 82--87.

\bibitem[Mos65]{Mos65}
J.~Moser,
\emph{On the volume elements on a manifold},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{120} (1965), 286--294.
\href{https://doi.org/10.1090/S0002-9947-1965-0182927-5}{doi:10.1090/S0002-9947-1965-0182927-5}.

\bibitem[Py06]{Py06}
P.~Py,
\emph{Quasi-morphismes et invariant de Calabi},
Ann.\ Sci.\ \'Ecole Norm.\ Sup.\ (4) \textbf{39} (2006), no.~1, 177--195.
\href{https://doi.org/10.1016/j.ansens.2005.11.003}{doi:10.1016/j.ansens.2005.11.003}.

\bibitem[RS75]{RS75}
D.~Ruelle and D.~Sullivan,
\emph{Currents, flows and diffeomorphisms},
Topology \textbf{14} (1975), no.~4, 319--327.
\href{https://doi.org/10.1016/0040-9383(75)90016-6}{doi:10.1016/0040-9383(75)90016-6}.

\bibitem[Sma59]{Sma59}
S.~Smale,
\emph{Diffeomorphisms of the \(2\)-sphere},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{10} (1959), 621--626.
\href{https://doi.org/10.1090/S0002-9939-1959-0112149-8}{doi:10.1090/S0002-9939-1959-0112149-8}.

\bibitem[Sul76]{Sul76}
D.~Sullivan,
\emph{Cycles for the dynamical study of foliated manifolds and complex manifolds},
Invent.\ Math.\ \textbf{36} (1976), 225--255.
\href{https://doi.org/10.1007/BF01390011}{doi:10.1007/BF01390011}.

\end{thebibliography}
\end{document}